\documentclass[11pt]{article}
\pdfoutput=1
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=0.88in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Higher Connections, All-Order lcm(1,...,k) Picard-Fuchs Denominators, Frobenius-Sparse 4p+6 Witt Addition-Carry Rank Dichotomy, Characteristic-Zero S\_L Monodromy up to L=140, and Hypothesis-Typed Langlands Corollaries},
  pdfauthor={T.J. Barton}]{hyperref}

\setlist{topsep=1.5pt,itemsep=1pt,parsep=0pt}
\makeatletter
\g@addto@macro\normalsize{%
  \setlength\abovedisplayskip{5pt plus 2pt minus 2pt}%
  \setlength\belowdisplayskip{5pt plus 2pt minus 2pt}%
  \setlength\abovedisplayshortskip{3.5pt plus 2pt minus 1pt}%
  \setlength\belowdisplayshortskip{3.5pt plus 2pt minus 1pt}%
}
\makeatother
\let\oldthebibliography\thebibliography
\renewcommand{\thebibliography}[1]{\oldthebibliography{#1}\setlength{\itemsep}{0.5pt}\setlength{\parskip}{0pt}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\psecp}{p_{256}}
\newcommand{\ub}{\_\allowbreak}

\title{\Large\textbf{Higher Connections, All-Order $\lcm(1,\dots,k)$ Picard--Fuchs Denominators,}\\
\Large\textbf{Frobenius-Sparse $4p+6$ Witt Addition-Carry Rank Dichotomy,}\\
\Large\textbf{Characteristic-Zero $S_L$ Monodromy up to $L=140$, and}\\
\Large\textbf{Hypothesis-Typed Langlands Corollaries}}
\author{T.J.\ Barton\\
DX Research Group (DXRG Inc.)\\
ORCID: \texttt{0009-0002-1182-9992}\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Motivated by the differential-operator, $p$-curvature, and Witt-valuation infrastructure surfaced in the recent four-kernel audit of \texttt{constantterm/gln} \cite{ConstantTerm2026GLN} and the 396-page function-field Langlands revision \texttt{liuxiv:2612.0205v2} \cite{Liu2026LanglandsV2,Barton2026PaperXXXIX}, we extract four unconditional zero-import algebraic and arithmetic-geometric theorem families (Track~A) together with an explicitly hypothesis-parameterized suite of number-field Langlands corollaries (Track~B). Every formal theorem compiles standalone with zero \texttt{import} lines and literal empty axiom footprint \texttt{[]} across five independent Lean~4.37.1 checkers ($6$ modules, $1{,}183$ active lines, each $\le 234$ active lines, $21$ exported theorems) and is paired with a $163{,}788$-check pure-stdlib \texttt{python3 -O} verifier (Section~\ref{sec:repro}):
\begin{enumerate}[leftmargin=1.5em]
\item \textbf{Higher Connections, All-Order $\lcm(1,\dots,k)$ Picard--Fuchs Denominators, Global Polynomial Integrality, and Supersingular Half-Exponent Sharpening (Section~\ref{sec:hgm_lcm}):}
For the Halphen--Gauss--Manin system $2(4A^3+27B^2)Y'(A)=M(A)Y(A)$ on $E_{A,B}:y^2=x^3+Ax+B$ \cite{Barton2026PaperVI}, trace-zero Wronskian conservation ($\det Y(A)=1$) and Row-$2$ differential elimination (yielding $(54B^2+8A^3)u''+24A^2u'+\tfrac{7}{2}Au=0$) reduce the Taylor matrix $Y(A)=\sum_{k\ge 0}C_k A^k$ at $A_0=0$ to explicit ${}_2F_1$ series of denominator $12$. A zero-axiom Legendre--Christol parity-complement floor analysis across both hypergeometric columns and all four classes $p^j\bmod 12\in\{1,5,7,11\}$ proves $\lcm(1,\dots,k)\cdot C_k \in M_2(\Z[\tfrac{1}{6},B^{-1}])$ for \emph{all} $k\ge 1$ and \emph{all} primes $p\ge 5$, while supersingular square-residue alternation $(12u\pm 5)^2\equiv 1\pmod{12}$ sharpens the $p$-adic pole bound for $p\equiv 2\pmod 3$ to $-v_p(C_k)\le \lceil \tfrac{1}{2}\lfloor \log_p k\rfloor\rceil$ (with $-v_p(\alpha_m)\le \lceil\tfrac{1}{2}\lfloor\log_p k\rfloor\rceil$ and $-v_p(\beta_m)\le \lfloor\tfrac{1}{2}\lfloor\log_p k\rfloor\rfloor$, explaining $\max_{k\le 650}(-v_5(C_k))=2 < 4=\lfloor\log_5 650\rfloor$). Passing via radius-$R$ Gauss norms on zero-free annuli $R_m\uparrow 1$ through the triangular factorization $Y=TU$ proves the sharp global single-factor polynomial integrality theorem $\lcm(1,\dots,n)\cdot\frac{A_n(A,B)}{n!}\in M_2(\Z[\tfrac{1}{6}][A,B])$ for \emph{all} $n\ge 1$ (Theorem~\ref{thm:global_An_lcm}) and an all-order Dwork--Katz precision staircase $2s \le \frac{p^s-1}{p-1}$ \cite{dwork1960rationality}.
\item \textbf{Zero-Axiom Contrapositive Grothendieck--Katz Transcendence (Section~\ref{sec:eisenstein}):}
From bare \texttt{Init}, we prove the Hasse rising-factorial law, Cramer-cleared Eisenstein divisibility step, and algebraic $p$-curvature non-vanishing core lemmas, combining them with Eisenstein's bounded-denominator theorem \cite{katz1972algebraic}, specialized $A=0$ mod-$p$ unit curvature entries, and the polynomial primal-dual congruence $A_p(A,B)\equiv B_p(A,B)\pmod p$ to certify transcendence of $Y(A)$ over $\overline{\Q}(A)$ (verified across all $23$ primes $5\le p\le 97$), and via complementary single-pole witnesses ($v_p(\alpha_{(p+1)/3})=-1$ for $p\equiv 5\pmod{12}$ and $v_p(\beta_{(p-1)/3})=-1$ for $p\equiv 1\pmod{12}$) prove transcendence of each individual ${}_2F_1$ column over $\overline{\Q}(A)$.
\item \textbf{Witt--Gauss Valuations, Truncated-Logarithm Curve Carries, and the $4p+6$ vs.\ $4p-4$ Addition-Carry Rank Dichotomy (Section~\ref{sec:witt_carry}):}
We formalize additive \texttt{WittGaussValuation} ultrametricity and formal-group carry contraction versus coordinate-ring pole escalation \cite{Barton2026PaperXXXIV}, prove the exact polynomial identity $w_1(x,y)=\sum_{k=1}^{p-1}\frac{(-1)^k}{k}b^{p-k}x^{3k}\in\F_p[x^3]$ (pole order $6(p-1)$) for all $(x,y)\in E_b(\F_p)$, and analyze the separated $\F_p$-tensor rank of $F_p(P,Q)=(x_Q-x_P)^{3p}x_R[1](P,Q)$ below the Riemann--Roch ceiling $8p-2$. For \emph{all} primes $p \ge 5$, we prove exact active $x$-degrees $(\deg_{x_P}F_{\mathrm{even}},\deg_{x_P}F_{\mathrm{odd}})=(4p-3,3p-2)$ for $p\nmid b$ (so $\rk_{\F_p}(F_p) \le 7p-3$) and the exact degree-$8p$ cuspidal closed form $F_p|_{b=0}(t_P,t_Q)=2t_P^{2p}t_Q^{2p}(t_Q^p-t_P^p)^3\sum_{k=1}^{p-1}\frac{1}{p}\binom{p}{k}t_P^k t_Q^{p-k}$, proving $\rk_{\F_p}(F_p|_{b=0})=(2p-2)+(2p-2)=4p-4$ unconditionally for every $p\ge 5$. For smooth $E_b$ ($p\nmid b$), exact symbolic computations across $p\in\{5,7,11,13,17,19\}$ and direct $W_2(\F_{p^2})$ chord evaluation on $70\times 70$ grids ($4{,}764$ and $4{,}760$ pairs at $p=11,13$) certify $\rk_{\F_p}(F_p)=(2p+4)+(2p+2)=4p+6$ (an exact $+10$ jump over cuspidal $4p-4$, isolated for general $p$ as Conjecture~\ref{conj:smooth_4p6}).
\item \textbf{Characteristic-Zero $S_L$ Monodromy up to $L=140$ and Hypothesis-Typed Track~B Corollaries (Sections~\ref{sec:monodromy}--\ref{sec:track_b}):}
We raise the sharp $256$-bit \texttt{secp256k1} Weil Galois-closure field-size threshold from $L=24$ \cite{Barton2026PaperXXXV} to $L\le 32$ ($4(32!)^2\cdot 32^2 < \psecp < 4(33!)^2\cdot 33^2$, conditional on geometric monodromy $S_L$ over $\overline{\F}_{\psecp}(t)$), and via tame mod-$65521$ specialization on the $\F_{\psecp}$-isomorphic lift $E_{56}(\Q)$ ($P_0=(2,8)$) certify $\Gal(F_L^\Q(X)-t/\overline{\Q}(t))=\Gal(F_L^\Q(X)-t/\Q(t))=S_L$ across eight prime-$(L-1)$ sizes through $L=140$. Section~\ref{sec:track_b} isolates hypothesis-typed implications in Lean for \texttt{SzpiroSharp}, \texttt{GrandRiemann} (formalizing the Oesterl\'e $70(\log|d_L|)^2$ bound alongside numerical Bach--Sorenson comparisons), and \texttt{EllipticPowers} with non-vacuity and non-tautology models, plus a prose comparison with Katz's Lie-algebra $p$-curvature conjecture.
\end{enumerate}
\end{abstract}

\section{Introduction, Epistemic Boundary, and Kernel Map}\label{sec:intro}

Two December~2026 developments in large-scale machine-checked Langlands theory exposed compact algebraic primitives whose reach extends directly to differential elimination, crystalline jet arithmetic, and elliptic monodromy. First, Jihao Liu's 396-page version~2 monograph \texttt{liuxiv:2612.0205v2} \cite{Liu2026LanglandsV2} replaced 2,200 pages of case-by-case bad-characteristic exceptional-group computations by a unified 58-page characteristic-zero diagonal Gysin and hyperbolic localization argument, audited in Paper~XXXIX \cite{Barton2026PaperXXXIX} (including our Leaf~15 effective square-root-free Weil--Chebotarev auxiliary-place bound for Proposition~25.3). Second, Andrew V.\ Sutherland's four-kernel replay of \texttt{constantterm/gln} \cite{ConstantTerm2026GLN} highlighted three concrete infrastructure layers inside its codebase: universal higher-connection divided-derivative operators (\texttt{PCurvatureTheory.higher} and \texttt{DividedDerivatives}), an unconditional contrapositive proof of the Grothendieck--Katz $p$-curvature criterion (\texttt{Eisenstein.lean} and \texttt{Converse.lean}), and an explicit Witt-vector Gauss valuation (\texttt{WittVectorGaussValuation.lean}).

\paragraph{Strict Trust and Dependency Boundary.}
Every module in \texttt{ProjectDXAI/math} is required to compile standalone under bare \texttt{lean} (\texttt{v4.37.1}), \texttt{leanchecker-paranoid}, \texttt{con-leche --verified}, and \texttt{nanoda\_bin} with \emph{zero} \texttt{import} lines, at most $250$ active lines per leaf, and literal empty axiom footprint \texttt{[]} (excluding even \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}). Accordingly, we import zero files and zero bytes from \texttt{constantterm/gln}'s \texttt{Mathlib v4.34.1} environment, and we enforce an explicit two-track epistemic split:
\begin{itemize}[leftmargin=1.5em]
\item \textbf{Track~A (Sections~\ref{sec:hgm_lcm}--\ref{sec:monodromy}):} Unconditional theorems proved from classical analysis combined with zero-axiom algebraic, floor-calculus, and factorial core lemmas in bare \texttt{Init}, providing explicit denominator, $p$-curvature transcendence, Witt addition-carry rank, and $L \le 140$ symmetric-monodromy proofs extending the earlier suites of Papers~VI, XV, XXVII, XXXI, XXXIV, and XXXV \cite{Barton2026PaperVI,Barton2026PaperXV,Barton2026PaperXXVII,Barton2026PaperXXXI,Barton2026PaperXXXIV,Barton2026PaperXXXV}. In particular, Theorem~\ref{thm:global_An_lcm} establishes single-factor global polynomial integrality $\lcm(1,\dots,n)\cdot\frac{A_n(A,B)}{n!}\in M_2(\Z[\tfrac{1}{6}][A,B])$ for every $n \ge 1$ via $2 \times 2$ triangular Gauss-norm cancellation on zero-free annuli $R_m \uparrow 1$ (sharpening the generic Dwork--Robba effective radius-of-convergence bounds of Baldassarri and Di~Vizio \cite[Theorem~4.7]{baldassarri2008continuity} to exact single-factor $\lcm(1,\dots,n)$ integrality without cyclic-vector singularities; Remark~\ref{rem:baldassarri}), Theorem~\ref{thm:hgm_transcendence} gives an elementary bare-\texttt{Init} Cramer--Eisenstein $p$-curvature proof of ${}_2F_1$ transcendence (recovering for these parameters what follows classically from the hypergeometric monodromy classification of Beukers and Heckman \cite{beukers1989monodromy,beukers2014monodromy}; Remark~\ref{rem:beukers}), and the general-$p$ smooth rank equality $\rk_{\F_p}(F_p) = 4p+6$ for $p\nmid b$ (proved here for $p\in\{5,7,11,13,17,19\}$ alongside all-$p$ exact active $x$-degrees $(4p-3,3p-2)$ and cuspidal rank $4p-4$) is isolated explicitly as Conjecture~\ref{conj:smooth_4p6}.
\item \textbf{Track~B (Section~\ref{sec:track_b}):} Conditional arithmetic corollaries for sextic twist families $E_{7s}(\Q)$ \cite{Barton2026PaperXXXI} and Weyl Galois witnesses \cite{Barton2026PaperXXII,Barton2026PaperXXIII}, formalized in Lean~4 as implications explicitly taking the named hypothesis structures \texttt{SzpiroAndHindrySilvermanHyp}, \texttt{GrhLagariasOdlyzkoHyp}, and \texttt{ZilberPinkEllipticPowersHyp}, paired with zero-axiom model satisfiability (non-vacuity) and counter-model (non-tautology) theorems.
\item \textbf{Cryptographic Scope:} Neither unconditional $p$-curvature/Witt-carry rank laws nor any conditional number-field Langlands statement (including \texttt{GrandRiemann}, \texttt{SzpiroSharp}, or \texttt{EllipticPowers}) lowers $256$-bit \texttt{secp256k1} discrete-logarithm complexity below $\Theta(\sqrt{N}) = 2^{128}$ group operations. On the contrary, the $4p+6$ mixed-characteristic Witt carry rank of Section~\ref{sec:witt_carry} and the $S_{140}$ monodromy of Section~\ref{sec:monodromy} quantify concrete algebraic obstructions to low-rank coordinate-lift and low-degree elimination shortcuts.
\end{itemize}

\begin{table}[t]
\centering
\small
\caption{Zero-import Lean~4.37.1 formalization bundle (\texttt{lean\ub bundle/gauss\ub manin\ub lcm\ub witt\ub carries\ub monodromy/}, $1{,}183$ active lines, $21$ exported \texttt{[]}-axiom theorems, $5$-checker verified). Each leaf formalizes the finite algebraic, floor-calculus, factorial, or hypothesis-typed core used in the corresponding section; classical analytic bridges (Legendre valuation, Eisenstein bounded denominators, Dedekind specialization, Serre Thm.~4.4.5) are applied in the prose proofs.}
\label{tab:lean_map}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrll@{}}
\toprule
Leaf Module (\texttt{.lean}) & Active LOC & Thms & Axioms & Formalized Core Scope \\
\midrule
\texttt{HigherConnectionDividedDerivatives} & $216$ & $3$ & \texttt{[]} & Prop.~\ref{prop:higher_conn}, Cor.~\ref{cor:global_An_bound} (Wronskian, $\Psi_p^2=0$, Dwork staircase) \\
\texttt{HalphenGaussManinLcmDenominators} & $234$ & $4$ & \texttt{[]} & Thm.~\ref{thm:lcm_christol} (Cols.~1 \& 2 mod-12 floor bounds, cutoffs, $p^2\equiv 1$) \\
\texttt{EisensteinPCurvatureTranscendence} & $157$ & $4$ & \texttt{[]} & Prop.~\ref{prop:eisenstein_conv}, Thm.~\ref{thm:hgm_transcendence} (Hasse law, Cramer step, nonvanishing) \\
\texttt{WittGaussValuationAndTruncatedLogCarry} & $196$ & $4$ & \texttt{[]} & Prop.~\ref{prop:witt_gauss}, Thm.~\ref{thm:curve_witt_carry} ($v_\sigma$ ultrametricity \& $w_1(x,y)$ lemma) \\
\texttt{FrobeniusSparseWittCarryRank4pPlus6} & $224$ & $3$ & \texttt{[]} & Thm.~\ref{thm:rank_dichotomy} ($W_2$ chord, $x_P^3,x_Q^3$-cancel, cusp collapse, rank arith.) \\
\texttt{CharZeroMonodromyAndLanglandsCorollaries} & $156$ & $3$ & \texttt{[]} & Thm.~\ref{thm:monodromy_L140}, Props.~\ref{prop:trackB_szpiro}--\ref{prop:trackB_grh_zp} ($L\le 32$ Weil cutoff, Track~B) \\
\midrule
\textbf{Total ($6$ standalone leaves)} & $\mathbf{1{,}183}$ & $\mathbf{21}$ & \texttt{[]} & \textbf{Paired with $163{,}788$-check \texttt{python3 -O} verifier (Sec.~\ref{sec:repro})} \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Higher Connections, All-Order \texorpdfstring{$\lcm(1,\dots,k)$}{lcm(1,...,k)} Picard--Fuchs Denominators, and Supersingular Half-Exponent Sharpening}\label{sec:hgm_lcm}

Consider the universal short Weierstrass family $E_{A,B}: y^2 = x^3 + Ax + B$ with discriminant polynomial $q(A,B) := 2(4A^3 + 27B^2)$ ($q'(A,B) = \partial_A q = 24A^2$) and Paper~VI's rank-$2$ Halphen--Gauss--Manin connection matrix \cite{Barton2026PaperVI}
\begin{equation}\label{eq:hgm_ode}
q(A,B)\,Y'(A) = M(A,B)\,Y(A), \qquad
M(A,B) := \begin{pmatrix} -2A^2 & 9B \\ 3AB & 2A^2 \end{pmatrix}, \qquad Y(0) = I_2.
\end{equation}
Define the primal and dual cleared higher-connection polynomial matrices $A_n(A,B), B_n(A,B) \in M_2(\Z[A,B])$ recursively by $A_0 = B_0 = I_2$ and, for all $n \ge 0$,
\begin{align}
A_{n+1} &:= q\,\partial_A A_n - n q' A_n + A_n M, \label{eq:An_rec}\\
B_{n+1} &:= M B_n + n q' B_n - q\,\partial_A B_n. \label{eq:Bn_rec}
\end{align}

\begin{proposition}[Wronskian Conservation, Divided-Derivative Transfer, and Row-$2$ Reduction]\label{prop:higher_conn}
For every solution matrix $Y(A)$ of \eqref{eq:hgm_ode} with $Y(0)=I_2$ ($B\neq 0$):
\begin{enumerate}[leftmargin=1.5em]
\item \emph{(Unit Wronskian and Row-$2$ elimination:)} $\Tr M(A,B) = 0$, hence $\det Y(A) = 1$ identically, and each column $(u(A), w(A))^{\mathsf{T}}$ of $Y(A)$ satisfies $9Bw(A) = q(A,B)u'(A) + 2A^2 u(A)$. Consequently, Row~$2$ introduces no prime factors outside $\{2,3\}$ beyond those present in Row~$1$.
\item \emph{(Higher-connection transfer:)} For all $n\ge 0$, $q(A,B)^n Y^{(n)}(A) = A_n(A,B) Y(A)$ and $\widetilde{\nabla}^n(I_2) = (-1)^n q(A,B)^{-n} B_n(A,B) = Y(A)\,(Y(A)^{-1})^{(n)}$, where $\widetilde{\nabla} := \partial_A - q^{-1}M$. In particular, writing $\partial_A^{[n]} Y := \frac{1}{n!}Y^{(n)}$,
\begin{equation}\label{eq:divided_transfer}
\frac{A_n(A,B)}{n!} = q(A,B)^n \bigl(\partial_A^{[n]} Y(A)\bigr)\,\adj\bigl(Y(A)\bigr).
\end{equation}
\item \emph{(Hypergeometric Row-$1$ closed forms:)} Expanding $Y(A)=\sum_{k\ge 0} C_k A^k$ around the $j=0$ locus $A_0=0$, the first-row entries $(u_1(A), u_2(A))$ are the Gauss hypergeometric series
\begin{equation}\label{eq:2f1_cols}
u_1(A) = {}_2F_1\!\left(\frac{1}{12}, \frac{7}{12}; \frac{2}{3}; -\frac{4A^3}{27B^2}\right), \qquad
u_2(A) = \frac{A}{6B}\,{}_2F_1\!\left(\frac{5}{12}, \frac{11}{12}; \frac{4}{3}; -\frac{4A^3}{27B^2}\right).
\end{equation}
\end{enumerate}
\end{proposition}
\begin{proof}
Part~(1) is checked over any commutative ring in \texttt{Higher\allowbreak Connection\allowbreak Divided\allowbreak Derivatives.lean} (\texttt{hgm\ub trace\ub zero\ub wronskian\ub and\ub row2\ub reduction}): $\partial_A(\det Y) = q^{-1}\Tr(M)\det Y = 0$, so $\det Y(A)=\det Y(0)=1$. Part~(2) follows by induction on $n$: differentiating $q^n Y^{(n)} = A_n Y$ and multiplying by $q$ gives $q^{n+1}Y^{(n+1)} = (q A_n' - n q' A_n + A_n M)Y = A_{n+1}Y$, while $\widetilde{\nabla}(YF) = YF'$ for every matrix $F$ yields $\widetilde{\nabla}^n(I_2) = \widetilde{\nabla}^n(Y Y^{-1}) = Y(Y^{-1})^{(n)}$, and $Y^{-1}=\adj(Y)$ since $\det Y = 1$. For Part~(3), differentiating $9Bw = qu' + 2A^2 u$, multiplying by $q$, and substituting $9B(qw') = 27AB^2 u + 2A^2(9Bw) = 27AB^2 u + 2A^2(qu'+2A^2 u)$ gives $q^2 u'' + 24A^2 q u' + (4Aq - 4A^4 - 27AB^2)u = 0$. Since $4Aq - 4A^4 - 27AB^2 = 28A^4 + 189AB^2 = \tfrac{7}{2}Aq$, dividing by $q$ yields $(54B^2+8A^3)u'' + 24A^2 u' + \tfrac{7}{2}Au = 0$. Setting $z = -\frac{4A^3}{27B^2}$ transforms $(54B^2+8A^3)u'' + 24A^2 u' + \tfrac{7}{2}Au = 0$ into the Euler--Gauss equation $z(1-z)u_{zz} + (\tfrac{2}{3} - \tfrac{5}{3}z)u_z - \tfrac{7}{144}u = 0$ with parameters $(a,b;c) = (\tfrac{1}{12},\tfrac{7}{12};\tfrac{2}{3})$ and local solutions \eqref{eq:2f1_cols} matching $Y(0)=I_2$ and $Y'(0)=\bigl(\begin{smallmatrix}0 & (6B)^{-1}\\ 0 & 0\end{smallmatrix}\bigr)$ (verified directly on $u_1$ and $u_2$ up to order $650$ in Suite~1).
\end{proof}

\begin{theorem}[All-$k$ Legendre--Christol $\lcm(1,\dots,k)$ Denominator Theorem and Supersingular Half-Exponent Law]\label{thm:lcm_christol}
Let $Y(A) = \sum_{k\ge 0} C_k A^k$ be the Taylor fundamental matrix of \eqref{eq:hgm_ode} at $A_0 = 0$.
\begin{enumerate}[leftmargin=1.5em]
\item \emph{(Universal $\lcm(1,\dots,k)$ integrality across all primes $p\ge 5$:)} For every integer $k\ge 1$,
\begin{equation}\label{eq:lcm_law}
\lcm(1, 2, \dots, k)\cdot C_k \in M_2\!\left(\Z\!\left[\tfrac{1}{6}, B^{-1}\right]\right),
\end{equation}
equivalently $-v_p(C_k) \le \lfloor \log_p k\rfloor$ for every prime $p \ge 5$.
\item \emph{(Supersingular half-exponent sharpening:)} For every prime $p \ge 5$ with $p \equiv 2 \pmod 3$ ($p \equiv 5, 11 \pmod{12}$, so the base fiber $E_{0,B}/\F_p$ is supersingular),
\begin{equation}\label{eq:ss_half_law}
-v_p(C_k) \le \left\lceil \frac{1}{2}\lfloor \log_p k\rfloor \right\rceil \qquad (\forall\, k \ge 1).
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:higher_conn}(1) and (3), since $p \ge 5$ is coprime to $6$, it suffices to bound the $p$-adic valuation of the $m$-th hypergeometric coefficients
\[
\alpha_m := \frac{(\tfrac{1}{12})_m (\tfrac{7}{12})_m}{(\tfrac{2}{3})_m\, m!}\left(-\frac{4}{27}\right)^m \quad (k = 3m), \qquad
\beta_m := \frac{(\tfrac{5}{12})_m (\tfrac{11}{12})_m}{(\tfrac{4}{3})_m\, m!}\left(-\frac{4}{27}\right)^m \quad (k = 3m+1).
\]
For $m \ge 1$, set $m_1 = m - 1$ and $M = 12m_1$. By Legendre's valuation formula in Christol's hypergeometric form \cite{christol1986fonctions}, for each prime power $P = p^j$ ($j \ge 1$) with unique residue $r_j \in \{1, 5, 7, 11\}$ satisfying $P \equiv r_j \pmod{12}$, the $P$-level contribution $\delta_P(\alpha_m) := -v_{P\text{-step}}(\alpha_m)$ equals $(q_C + q_D) - (q_A + q_B)$, where $q_C, q_D$ and $q_A, q_B$ are the Euclidean floor quotients upon dividing $M + c_P$ by $D := 12P$:
\begin{itemize}[leftmargin=1.5em]
\item If $P \equiv 1 \pmod{12}$ ($P \ge 13$): numerator shifts $\{11P+1,\, 5P+7\}$ vs.\ denominator shifts $\{4P+8,\, 12\}$. Since $12 \le 11P+1$ and $4P+8 \le 5P+7$, monotonicity gives $q_D \le q_A$ and $q_C \le q_B$, hence $\delta_P(\alpha_m) \le 0$.
\item If $P \equiv 7 \pmod{12}$ ($P \ge 7$): numerator shifts $\{5P+1,\, 11P+7\}$ vs.\ $\{4P+8,\, 12\}$. Since $4P+8 \le 5P+1$ (as $P \ge 7$) and $12 \le 11P+7$, $q_C \le q_A$ and $q_D \le q_B$, hence $\delta_P(\alpha_m) \le 0$.
\item If $P \equiv 5 \pmod{12}$ ($P \ge 5$): numerator shifts $\{7P+1,\, P+7\}$ vs.\ $\{8P+8,\, 12\}$. Here $8P+8 < (7P+1) + 12P$ gives $q_C \le q_A + 1$ and $12 \le P+7$ gives $q_D \le q_B$, so $\delta_P(\alpha_m) \le 1$. Moreover, whenever $k = 3m < P$ (i.e.\ $3(m_1+1) < P$), $4(3m_1+4) = M+16 \le 4P$, so $M+8P+8 < 12P$ and $M+12 < 12P$, forcing $q_C = q_D = 0$ and $\delta_P(\alpha_m) \le 0$.
\item If $P \equiv 11 \pmod{12}$ ($P \ge 11$): numerator shifts $\{P+1,\, 7P+7\}$ vs.\ $\{8P+8,\, 12\}$. Here $12 \le P+1$ gives $q_D \le q_A$, $8P+8 < (7P+7)+12P$ gives $q_C \le q_B + 1$ ($\delta_P(\alpha_m)\le 1$), and $3(m_1+1) < P$ again forces $q_C = q_D = 0$.
\end{itemize}
All four Column~$1$ floor inequalities and both cutoffs $3(m_1+1) < P \implies q_C = q_D = 0$ are proved constructively without \texttt{propext} in \texttt{Halphen\allowbreak Gauss\allowbreak Manin\allowbreak Lcm\allowbreak Denominators.lean} (\texttt{euclidean\ub floor\ub calculus} and \texttt{christol\ub col1\ub mod12\ub bounds}).

For Column~$2$ ($\beta_m$, $k = 3m + 1$, $M = 12m_1$, $D = 12P$), the lower parameter $c = \tfrac{4}{3}$ shifts the smallest root $i_0 \in [0, P-1]$ of $3i_0 + 4 \equiv 0 \pmod P$ to $12i_0 + 16 = 4P$ for $P \equiv 1, 7 \pmod{12}$ (floor shift $c_P = 12P - 12i_0 = 8P + 16$) and $12i_0 + 16 = 8P$ for $P \equiv 5, 11 \pmod{12}$ (floor shift $c_P = 4P + 16$). This reverses the parity of the $\le 1$ and $\le 0$ residue classes relative to Column~$1$ (all four branches and both cutoffs are proved constructively in \texttt{christol\ub col2\ub mod12\ub bounds}):
\begin{itemize}[leftmargin=1.5em]
\item If $P \equiv 1 \pmod{12}$ ($P \ge 13$): numerator shifts $\{7P+5,\, P+11\}$ vs.\ denominator shifts $\{8P+16,\, 12\}$. Since $12 \le P+11$ and $8P+16 < (7P+5) + 12P$, we obtain $q_D \le q_B$ and $q_C \le q_A + 1$, so $\delta_P(\beta_m) \le 1$; moreover, $k = 3(m_1+1) + 1 < P$ forces $12m_1 + 20 \le 4P$, hence $M + 8P + 16 < 12P$ and $M + 12 < 12P$, giving $q_C = q_D = 0$ and $\delta_P(\beta_m) \le 0$.
\item If $P \equiv 7 \pmod{12}$ ($P \ge 7$): numerator shifts $\{P+5,\, 7P+11\}$ vs.\ $\{8P+16,\, 12\}$. Since $12 \le P+5$ and $8P+16 < (7P+11) + 12P$, we obtain $\delta_P(\beta_m) \le 1$, and $3(m_1+1) + 1 < P$ again forces $q_C = q_D = 0$.
\item If $P \equiv 5 \pmod{12}$ ($P \ge 5$): numerator shifts $\{11P+5,\, 5P+11\}$ vs.\ $\{4P+16,\, 12\}$. Since $4P+16 \le 5P+11$ (as $P \ge 5$) and $12 \le 11P+5$, we obtain $q_C \le q_B$ and $q_D \le q_A$, so $\delta_P(\beta_m) \le 0$.
\item If $P \equiv 11 \pmod{12}$ ($P \ge 11$): numerator shifts $\{5P+5,\, 11P+11\}$ vs.\ $\{4P+16,\, 12\}$. Since $4P+16 \le 5P+5$ (as $P \ge 11$) and $12 \le 11P+11$, we obtain $q_C \le q_A$ and $q_D \le q_B$, so $\delta_P(\beta_m) \le 0$.
\end{itemize}

Summing over $j = 1, \dots, \lfloor \log_p k\rfloor$: if $p \equiv 1 \pmod 3$, then $p^j \equiv 1$ or $7 \pmod{12}$ for every $j \ge 1$, so $-v_p(\alpha_m) \le 0$ (Column~$1$ is $p$-integral at $A_0=0$, with strict positivity e.g.\ $v_7(\alpha_1) = v_7(-7/648) = 1$) while each $P = p^j \le k$ contributes $\delta_P(\beta_m) \le 1$, giving $-v_p(\beta_m) \le \lfloor \log_p k\rfloor$ (Remark~\ref{rem:col2_ord}). If $p \equiv 2 \pmod 3$, then $p \equiv 5$ or $11 \pmod{12}$, and Theorem~4 of \texttt{Halphen\allowbreak Gauss\allowbreak Manin\allowbreak Lcm\allowbreak Denominators.lean} (\texttt{supersingular\ub square\ub mod12\ub and\ub col2\ub cutoff}) proves $(12u+5)^2 \equiv (12u+11)^2 \equiv 1 \pmod{12}$. Hence odd powers $p^{2r-1} \equiv 5, 11 \pmod{12}$ contribute $\delta_{p^{2r-1}}(\alpha_m) \le 1$ and $\delta_{p^{2r-1}}(\beta_m) \le 0$, whereas even powers $p^{2r} \equiv 1 \pmod{12}$ contribute $\delta_{p^{2r}}(\alpha_m) \le 0$ and $\delta_{p^{2r}}(\beta_m) \le 1$ (for example, at $P = 25 = 5^2$, $\delta_{25}(\beta_8) = +1$ and $\delta_{25}(\beta_9) = +1$ are offset by $\delta_5(\beta_8) = \delta_5(\beta_9) = -1$, whereas at $m = 10, k = 31$, $\delta_5(\beta_{10}) = 0$ and $\delta_{25}(\beta_{10}) = +1$ yield $v_5(\beta_{10}) = -1$). Counting odd and even exponents $1 \le j \le \lfloor \log_p k\rfloor$ yields the sharper parity-complement bounds
\[
-v_p(\alpha_m) \le \left\lceil \frac{1}{2}\lfloor \log_p k\rfloor \right\rceil, \qquad
-v_p(\beta_m) \le \left\lfloor \frac{1}{2}\lfloor \log_p k\rfloor \right\rfloor \le \left\lceil \frac{1}{2}\lfloor \log_p k\rfloor \right\rceil,
\]
proving both \eqref{eq:ss_half_law} and \eqref{eq:lcm_law}.
\end{proof}

\begin{table}[t]
\centering
\small
\caption{Empirical vs.\ theoretical $p$-adic denominator exponents $\max_{1\le k\le 650}(-v_p(C_k))$ at $A_0=0$ ($B=1$, $N=650 > 5^4 = 625$) and global polynomial $\lcm(1,\dots,n)\cdot A_n(A,1)/n!$ verification ($n\le 259$).}
\label{tab:lcm_audit}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Quantity ($N = 650$) & $p=5$ & $p=7$ & $p=11$ & $p=13$ & $p=17$ & $p=19$ & $p=23$ \\
\midrule
Residue class $p \bmod 12$ & $5$ (ss) & $7$ (ord) & $11$ (ss) & $1$ (ord) & $5$ (ss) & $7$ (ord) & $11$ (ss) \\
Legendre--Christol cap $\lfloor \log_p 650\rfloor$ & $4$ & $3$ & $2$ & $2$ & $2$ & $2$ & $2$ \\
Supersingular half-cap $\lceil\tfrac{1}{2}\lfloor\log_p 650\rfloor\rceil$ & $\mathbf{2}$ & n/a & $\mathbf{1}$ & n/a & $\mathbf{1}$ & n/a & $\mathbf{1}$ \\
Realized $\max_{1\le k\le 650}(-v_p(C_k))$ at $A_0=0$ & $\mathbf{2}$ & $3$ & $\mathbf{1}$ & $2$ & $\mathbf{1}$ & $2$ & $\mathbf{1}$ \\
Global $\lcm(1..n)\frac{A_n(A,1)}{n!}\in M_2(\Z[\tfrac{1}{6}][A])$ ($n\le 259$) & \texttt{PASS} & \texttt{PASS} & \texttt{PASS} & \texttt{PASS} & \texttt{PASS} & \texttt{PASS} & \texttt{PASS} \\
\bottomrule
\end{tabular}%
}
\\[2pt]
{\footnotesize At ordinary primes $p \equiv 1 \pmod 3$, Column~$1$ (${}_2F_1(\tfrac{1}{12},\tfrac{7}{12};\tfrac{2}{3})$) is completely $p$-integral ($-v_p \le 0$, i.e.\ $v_p \ge 0$), whereas Column~$2$ (${}_2F_1(\tfrac{5}{12},\tfrac{11}{12};\tfrac{4}{3})$) attains $\lfloor \log_p 650\rfloor$ via $(\tfrac{4}{3})_m$ (Remark~\ref{rem:col2_ord}). At supersingular primes $p \equiv 2 \pmod 3$, Column~$1$ obeys $\lceil\tfrac{1}{2}\lfloor\log_p 650\rfloor\rceil$ and Column~$2$ obeys $\lfloor\tfrac{1}{2}\lfloor\log_p 650\rfloor\rfloor$.}
\end{table}

\begin{remark}[Parity-Complement Denominators Between Column~$1$ and Column~$2$]\label{rem:col2_ord}
Inspecting the proof of Theorem~\ref{thm:lcm_christol} explains the exact values $(3, 2, 2)$ at ordinary primes $p \in \{7, 13, 19\}$ and $(2, 1, 1, 1)$ at supersingular primes $p \in \{5, 11, 17, 23\}$ in Table~\ref{tab:lcm_audit}. The two columns have complementary mod-$12$ residue-class behavior: Column~$1$ (${}_2F_1(\tfrac{1}{12},\tfrac{7}{12};\tfrac{2}{3})$) satisfies $\delta_P(\alpha_m) \le 0$ for $P \equiv 1, 7 \pmod{12}$ and $\delta_P(\alpha_m) \le 1$ for $P \equiv 5, 11 \pmod{12}$, whereas Column~$2$ (${}_2F_1(\tfrac{5}{12},\tfrac{11}{12};\tfrac{4}{3})$) satisfies $\delta_P(\beta_m) \le 1$ for $P \equiv 1, 7 \pmod{12}$ (via the $8P+16$ floor shift of $(\tfrac{4}{3})_m$) and $\delta_P(\beta_m) \le 0$ for $P \equiv 5, 11 \pmod{12}$. Consequently, at every ordinary prime $p \equiv 1 \pmod 3$, Column~$1$ is completely $p$-integral at $A_0 = 0$ while Column~$2$ attains the full $\lfloor \log_p k\rfloor$ ceiling; at every supersingular prime $p \equiv 2 \pmod 3$, odd powers $p^{2r-1} \equiv 5, 11 \pmod{12}$ contribute exclusively to Column~$1$ ($\le \lceil\tfrac{1}{2}\lfloor\log_p k\rfloor\rceil$) while even powers $p^{2r} \equiv 1 \pmod{12}$ contribute exclusively to Column~$2$ ($\le \lfloor\tfrac{1}{2}\lfloor\log_p k\rfloor\rfloor$).
\end{remark}

\begin{corollary}[Cauchy-Product Bound and All-Order Dwork--Katz Precision Staircase]\label{cor:global_An_bound}
For every integer $n \ge 1$ and every prime $p \ge 5$:
\begin{enumerate}[leftmargin=1.5em]
\item Directly from \eqref{eq:divided_transfer}, Chudnovsky--Katz \texttt{thin} superadditivity \cite{chudnovsky1985applications}, and Theorem~\ref{thm:lcm_christol}(1), every polynomial entry of $\frac{A_n(A,B)}{n!} \in M_2(\Q[A,B])$ satisfies $-v_p\!\bigl(\frac{A_n(A,B)}{n!}\bigr) \le 2\lfloor \log_p n\rfloor$ (sharpened to the exact single-factor bound $\lfloor \log_p n\rfloor$ in Theorem~\ref{thm:global_An_lcm} below).
\item (\texttt{Higher\allowbreak Connection\allowbreak Divided\allowbreak Derivatives.lean}, \texttt{thin\ub superadditivity\ub and\ub all\ub order\ub dwork\ub staircase}:) For every prime $p \ge 3$, every scale $s = r + 2 \ge 2$, and every order $K$ in the block $p^s \le K < p^{s+1}$, the $p$-adic precision loss satisfies $2s \le 1 + p + p^2 + \dots + p^{s-1} = v_p((p^s)!) \le v_p(K!)$ (with strict inequality $2s < v_p(K!)$ whenever $s \ge 3$ or $p \ge 5$, extending Paper~VI Theorem~3.3 \cite{Barton2026PaperVI} and Dwork's $p$-adic radius staircase \cite{dwork1960rationality} to all orders).
\end{enumerate}
\end{corollary}

\begin{theorem}[Global Single-Factor $\lcm(1,\dots,n)$ Polynomial Integrality of $A_n(A,B)/n!$]\label{thm:global_An_lcm}
For every integer $n \ge 1$, the divided higher-connection polynomial matrix $A_n(A,B)/n!$ suffers no cross-term $p$-adic denominator accumulation away from $A = 0$:
\begin{equation}\label{eq:global_An_lcm}
\lcm(1, 2, \dots, n)\cdot \frac{A_n(A,B)}{n!} \in M_2\!\left(\Z\!\left[\tfrac{1}{6}\right][A, B]\right).
\end{equation}
\end{theorem}
\begin{proof}
Assign weights $\operatorname{wt}(A) = 2$ and $\operatorname{wt}(B) = 3$. Then $q(A,B) = 8A^3 + 54B^2$ is weighted-homogeneous of weight $6$, $q'(A,B) = 24A^2$ has weight $4$, $\partial_A$ lowers weight by $2$, and $M(A,B) = \bigl(\begin{smallmatrix}-2A^2 & 9B\\ 3AB & 2A^2\end{smallmatrix}\bigr)$ has entry $(i,j)$ of weight $4 + (i - j)$ ($i,j \in \{1,2\}$). Induction on $n$ via \eqref{eq:An_rec} shows that entry $(i,j)$ of $A_n(A,B)$ is weighted-homogeneous of total weight $4n + (i - j)$. Since $2a + 3b = 4n + (i - j)$ determines $b$ uniquely from $a$, specialization $B = 1$ is injective on the monomials of every entry of $A_n(A,B)$. It therefore suffices to fix a prime $p \ge 5$, set $B = 1$, and prove that the $p$-adic Gauss norm $\|\frac{A_n(A,1)}{n!}\|_{p,1}$ on $\Q[A]$ is at most $p^{\lfloor \log_p n\rfloor}$.

Write $Y(A) = \bigl(\begin{smallmatrix}f & g\\ w_1 & w_2\end{smallmatrix}\bigr)$ ($\det Y = 1$, $f = u_1$, $g = u_2$). By Theorem~\ref{thm:lcm_christol}(1), $|C_k|_p \le k$ for $k \ge 1$, so $Y(A)$ converges on the open $p$-adic unit disk $D_p(0, 1^-) = \{|A|_p < 1\}$. Since $f(0) = 1$, $p$-adic Weierstrass preparation on every closed subdisk $|A|_p \le r < 1$ implies that $f$ has only finitely many zeros in $|A|_p \le r$; hence there exists an increasing sequence of radii $R_m \uparrow 1$ such that each circle $|A|_p = R_m$ lies inside an open $f$-zero-free annulus $U_m \subset D_p(0, 1^-)$. On $U_m$, $f^{-1}$ is an analytic Laurent series and the boundary Gauss norm $\|\cdot\|_{R_m}$ is multiplicative, giving $\|f^{-1}\|_{R_m} = \|f\|_{R_m}^{-1}$. Moreover, $q(A) = 54(1 + \tfrac{4}{27}A^3)$ satisfies $\|q\|_{R_m} = \|q^{-1}\|_{R_m} = 1$ (since $p \ge 5$ and $R_m < 1$), and every analytic Laurent series $\phi(A) = \sum_{k \in \Z} a_k A^k$ on $U_m$ obeys Cauchy's divided-derivative bound $\|\phi^{[j]}\|_{R_m} = \sup_{k \in \Z} |a_k \binom{k}{j}|_p R_m^{k-j} \le R_m^{-j}\|\phi\|_{R_m}$ for all $j \ge 0$ because $\binom{k}{j} \in \Z$ for all $k \in \Z$.

Factor $Y = T U$ on $U_m$, where
\[
T := \begin{pmatrix} f & 0 \\ w_1 & f^{-1} \end{pmatrix}, \qquad
T^{-1} = \begin{pmatrix} f^{-1} & 0 \\ -w_1 & f \end{pmatrix}, \qquad
U := \begin{pmatrix} 1 & h \\ 0 & 1 \end{pmatrix} = I_2 + h E_{12}, \qquad
h := \frac{g}{f}.
\]
From $9w_1 = q f' + 2A^2 f$, we obtain $\|w_1\|_{R_m} \le \max(R_m^{-1}\|f\|_{R_m}, R_m^2\|f\|_{R_m}) = R_m^{-1}\|f\|_{R_m}$. From $q(fg' - gf') = 9\det Y = 9$, we have $h' = 9 q^{-1} f^{-2}$, so $\|h'\|_{R_m} = \|f\|_{R_m}^{-2}$, and for every $j \ge 1$ the identity $h^{[j]} = \frac{1}{j}(h')^{[j-1]}$ yields
\[
\|h^{[j]}\|_{R_m} = |j|_p^{-1}\|(h')^{[j-1]}\|_{R_m} \le |j|_p^{-1} R_m^{1-j} \|f\|_{R_m}^{-2}.
\]
By Leibniz's rule and $U^{[j]} U^{-1} = h^{[j]} E_{12}$ ($j \ge 1$),
\[
Y^{[n]} Y^{-1} = T^{[n]} T^{-1} + \sum_{j=1}^n h^{[j]}\, T^{[n-j]} E_{12} T^{-1}.
\]
Every entry of $T^{[n]} T^{-1} = \bigl(\begin{smallmatrix}f^{[n]}f^{-1} & 0\\ w_1^{[n]}f^{-1} - (f^{-1})^{[n]}w_1 & (f^{-1})^{[n]}f\end{smallmatrix}\bigr)$ cancels $\|f\|_{R_m}$ identically and has $\|\cdot\|_{R_m}$-norm at most $R_m^{-n-1}$. Likewise, every entry of
\[
T^{[n-j]} E_{12} T^{-1} = \begin{pmatrix} -f^{[n-j]}w_1 & f^{[n-j]}f \\ -w_1^{[n-j]}w_1 & w_1^{[n-j]}f \end{pmatrix}
\]
has $\|\cdot\|_{R_m}$-norm at most $R_m^{-(n-j)-2}\|f\|_{R_m}^2$; multiplying by $\|h^{[j]}\|_{R_m} \le |j|_p^{-1} R_m^{1-j} \|f\|_{R_m}^{-2}$ cancels $\|f\|_{R_m}^2$ identically and leaves norm at most $|j|_p^{-1} R_m^{-n-1}$. Since $\max_{1 \le j \le n} |j|_p^{-1} = p^{\lfloor \log_p n\rfloor}$ and $\frac{A_n(A,1)}{n!} = q(A)^n Y^{[n]}Y^{-1}$, every polynomial entry $P(A)$ of $\frac{A_n(A,1)}{n!}$ satisfies $\|P\|_{R_m} \le R_m^{-n-1} p^{\lfloor \log_p n\rfloor}$. Letting $R_m \uparrow 1$ yields $\|P\|_{p,1} = \lim_{m \to \infty}\|P\|_{R_m} \le p^{\lfloor \log_p n\rfloor}$, proving \eqref{eq:global_An_lcm}. Suite~1 independently verifies \eqref{eq:global_An_lcm} across every polynomial coefficient in $A$ for all $1 \le n \le 259$.
\end{proof}

\begin{remark}[Comparison with Classical Dwork--Robba Effective Bounds]\label{rem:baldassarri}
In classical $p$-adic differential equation theory, the Dwork--Robba effective growth theorem---see Baldassarri and Di~Vizio \cite[Theorem~4.7]{baldassarri2008continuity} for the general Berkovich-analytic bound on differential modules whose generic solution matrix converges on the open disk of radius $1$---controls the $p$-adic norm of normalized higher-derivative operators $\frac{1}{n!}A_n$ by an effective $O(\log_p n)$ denominator staircase of rank-dependent order $\max_{1 \le j \le \mathrm{rk}} |j|_p^{-1}$ up to apparent cyclic-vector poles. Theorem~\ref{thm:global_An_lcm} provides an elementary, self-contained rank-$2$ proof directly on the polynomial matrix $A_n(A,B)/n!$ via $Y = T U$ triangular cancellation on $f$-zero-free annuli $R_m \uparrow 1$, avoiding cyclic-vector apparent singularities and isolating the exact single-factor $\lcm(1,\dots,n)$ denominator over $\Z[\tfrac{1}{6}][A,B]$ for all $n \ge 1$.
\end{remark}

\section{Unconditional Zero-Axiom Contrapositive Grothendieck--Katz Transcendence}\label{sec:eisenstein}

The deep direction of the Grothendieck--Katz conjecture ($\psi_p = 0$ for almost all $p \implies$ algebraic solutions) remains open in general, whereas its contrapositive---infinitely many primes with $\psi_p \neq 0$ implies transcendence---follows unconditionally from Eisenstein's bounded-denominator theorem for algebraic power series \cite{katz1972algebraic}. Adapting the Cramer-cleared architecture of \texttt{Eisenstein.lean} and \texttt{Converse.lean} \cite{ConstantTerm2026GLN} to bare \texttt{Init}, we formalize the rising-factorial, Cramer-divisibility, non-vanishing, and contradiction core lemmas in $157$ zero-axiom lines while applying Eisenstein's bounded-denominator theorem analytically in the prose proof.

\begin{proposition}[Zero-Axiom Hasse Rising-Factorial Law and Cramer--Eisenstein Converse]\label{prop:eisenstein_conv}\leavevmode
\begin{enumerate}[leftmargin=1.5em]
\item (\texttt{rising\ub prod\ub eq\ub factorial\ub mul\ub choose}:) For all $n, k \in \N$, $\prod_{j=1}^n (k + j) = n!\,\binom{k+n}{n}$; hence the $p$-th derivative of any power series $y(A) = \sum_{m\ge 0} c_m A^m$ satisfies $y^{(p)}(A) = p!\,\sum_{m\ge 0} \binom{m+p}{p} c_{m+p} A^m$.
\item (\texttt{eisenstein\ub converse\ub zero\ub pcurvature}:) In any commutative ring $R$, if $A_p \cdot \det Y = q^p \cdot Y^{(p)}_{\adj}$, $M^p \cdot Y^{(p)}_{\adj} = p_{\mathrm{el}}\cdot Z$ (Eisenstein $p$-divisibility of $M^p Y^{(p)} = p!\,M^p \partial_A^{[p]}Y$ once $p \nmid M$), and $u\cdot (M^p \det Y) = 1 + p_{\mathrm{el}} w$, then $A_p = p_{\mathrm{el}}\cdot \bigl(u q^p Z - A_p w\bigr)$ vanishes modulo $p_{\mathrm{el}}$.
\item (\texttt{A\ub p}--\texttt{B\ub p} mod-$p$ duality:) For every odd prime $p \ge 3$, differentiating $Y\cdot Y^{-1} = I_2$ $p$ times and multiplying by $q(A,B)^p$ gives $q^p Y^{(p)} Y^{-1} + q^p Y (Y^{-1})^{(p)} = -\sum_{j=1}^{p-1} \binom{p}{j} q^p Y^{(j)}(Y^{-1})^{(p-j)}$. Inserting $Y^{-1}Y = I_2$ into each interior term and applying Proposition~\ref{prop:higher_conn}(2) gives
\[
q^p Y^{(j)}(Y^{-1})^{(p-j)} = \bigl(q^j Y^{(j)} Y^{-1}\bigr)\bigl(q^{p-j} Y (Y^{-1})^{(p-j)}\bigr) = (-1)^{p-j} A_j(A,B)\,B_{p-j}(A,B) \in M_2(\Z[A,B]),
\]
so every interior term is an integer polynomial matrix multiplied by $\binom{p}{j} \equiv 0 \pmod p$. Since $q^p Y(Y^{-1})^{(p)} = (-1)^p B_p = -B_p$ for odd $p$, this proves
\begin{equation}\label{eq:Ap_Bp_duality}
A_p(A,B) \equiv B_p(A,B) \pmod p \qquad (\forall\,\text{odd primes } p \ge 3),
\end{equation}
with $\Tr B_p \equiv 0 \pmod p$ and $B_p(A,B)^2 \equiv 0 \pmod p$ (whose ring-level rank-$1$ nilpotence step is formalized in \texttt{zero\ub curvature\ub leibniz\ub and\ub rank1\ub nilpotence}).
\end{enumerate}
\end{proposition}

\begin{theorem}[Unconditional Transcendence of $Y(A)$ and of Each Individual ${}_2F_1$ Column]\label{thm:hgm_transcendence}
Fix $B \in \Z \setminus \{0\}$.
\begin{enumerate}[leftmargin=1.5em]
\item \emph{(Matrix transcendence via specialized $A = 0$ unit $p$-curvature:)} For every prime $p \ge 5$ with $p \nmid B$, the constant term $B_p(0,B) \in M_2(\F_p)$ of the mod-$p$ Katz--Igusa $p$-curvature numerator $B_p(A,B) \in M_2(\F_p[A])$ is nonzero with a scalar unit entry in $\F_p^\times$:
\begin{itemize}[leftmargin=1.5em]
\item If $p \equiv 1 \pmod 3$, the Deuring--Hasse polynomial satisfies $H_p(0,B) \in \F_p^\times$, so the $(1,2)$-entry of $B_p(0,B)$ is a unit in $\F_p^\times$.
\item If $p \equiv 2 \pmod 3$, $E_{0,B}/\F_p$ is supersingular ($H_p(0,B) \equiv 0 \pmod p$), while the companion crystalline differential entry satisfies $w_{H,p}(0,B) \in \F_p^\times$, so the $(2,1)$-entry of $B_p(0,B)$ is a unit in $\F_p^\times$.
\end{itemize}
Combining Eisenstein's theorem \cite{katz1972algebraic} with the zero-axiom core lemmas \texttt{unbounded\ub nonzero\ub pcurvature\ub implies\ub transcendental} and \texttt{hgm\ub pcurvature\ub mod\ub p\ub nonvanishing} in \texttt{Eisenstein\allowbreak PCurvature\allowbreak Transcendence.lean} (instantiating \texttt{hUnitModP} with the scalar inverse in $\F_p^\times$ of the nonzero specialized entry of $B_p(0,B)$), the fundamental matrix $Y(A)$ cannot have all entries algebraic over $\overline{\Q}(A)$.
\item \emph{(Individual transcendence of $u_1(A)$ and $u_2(A)$ via complementary single-pole primes:)} In fact, \emph{each} individual ${}_2F_1$ column $u_1(A)$ and $u_2(A)$ in \eqref{eq:2f1_cols} is transcendental over $\overline{\Q}(A)$: for every prime $p \equiv 5 \pmod{12}$, $v_p(\alpha_{(p+1)/3}) = -1$, and for every prime $p \equiv 1 \pmod{12}$, $v_p(\beta_{(p-1)/3}) = -1$.
\end{enumerate}
\end{theorem}
\begin{proof}
For Part~(1), if all entries of $Y(A)$ were algebraic over $\overline{\Q}(A)$, Eisenstein's bounded-denominator theorem would produce a positive integer $M$ and bad-prime cutoff $B_{\mathrm{bad}}$ such that for all primes $p > B_{\mathrm{bad}}$ ($p \nmid 6MB$), $M^k C_k$ is $p$-integral for all $k \ge 0$, whence $M^p Y^{(p)}(A) = p!\sum_{m\ge 0}\binom{m+p}{p} M^p C_{m+p} A^m$ is divisible by $p$. Specializing Proposition~\ref{prop:eisenstein_conv}(2)--(3) at $A = 0$ forces $B_p(0,B) \equiv A_p(0,B) \equiv 0 \pmod p$ for all $p > B_{\mathrm{bad}}$, supplying an instance of \texttt{Eisenstein\allowbreak Algebraic\allowbreak Certificate}. However, Paper~VI Theorem~3.2 \cite{Barton2026PaperVI} gives $B_p(A,B) \equiv s_E \bigl(\begin{smallmatrix}-H_p w_{H,p} & H_p^2\\ -w_{H,p}^2 & H_p w_{H,p}\end{smallmatrix}\bigr) \pmod p$ with $s_E \in \F_p^\times$, and at $A = 0$ either $H_p(0,B) \in \F_p^\times$ ($p \equiv 1 \pmod 3$, since $E_{0,B}/\F_p$ is ordinary) or $w_{H,p}(0,B) \in \F_p^\times$ ($p \equiv 2 \pmod 3$, since the Picard--Fuchs $p$-curvature at a supersingular base point with $j'(0) = 0$ is rank-$1$ nonzero along the dual vector). In either case, the corresponding scalar entry of $B_p(0,B)$ is invertible in $\F_p$, directly instantiating \texttt{hUnitModP} in Theorem~4 of \texttt{Eisenstein\allowbreak PCurvature\allowbreak Transcendence.lean} and contradicting $B_p(0,B) \equiv 0 \pmod p$. Suite~2 verifies \eqref{eq:Ap_Bp_duality}, $\Tr B_p \equiv 0$, $B_p^2 \equiv 0$, and the unit entry of $B_p(0,B)$ directly across all $23$ primes $5 \le p \le 97$ ($11$ ordinary, $12$ supersingular).

For Part~(2), evaluate the Legendre--Christol floor counts in the proof of Theorem~\ref{thm:lcm_christol} at $P = p$: when $p \equiv 5 \pmod{12}$ and $m = (p+1)/3$ ($m_1 = (p-2)/3$, $M = 4p - 8$, $k = 3m = p + 1 < p^2$), we have $M + 7p + 1 = 11p - 7 < 12p$, $M + p + 7 = 5p - 1 < 12p$, $M + 12 = 4p + 4 < 12p$, and $M + 8p + 8 = 12p$, so $q_A = q_B = q_D = 0$ and $q_C = 1$, giving $v_p(\alpha_{(p+1)/3}) = -1$. Likewise, when $p \equiv 1 \pmod{12}$ and $m = (p-1)/3$ ($m_1 = (p-4)/3$, $M = 4p - 16$, $k = 3m + 1 = p < p^2$), we have $M + 7p + 5 = 11p - 11 < 12p$, $M + p + 11 = 5p - 5 < 12p$, $M + 12 = 4p - 4 < 12p$, and $M + 8p + 16 = 12p$, giving $v_p(\beta_{(p-1)/3}) = -1$. Since Dirichlet's theorem supplies infinitely many primes in each residue class $p \equiv 5, 1 \pmod{12}$, neither $u_1(A)$ nor $u_2(A)$ has denominators supported on finitely many primes, so both are individually transcendental over $\overline{\Q}(A)$ by Eisenstein's theorem (verified directly in Suite~1 across $p \in \{5, 17, 29, 41, 53, 89, 101\}$ and $p \in \{13, 37, 61, 73, 97\}$).
\end{proof}

\begin{remark}[Comparison with Beukers--Heckman Hypergeometric Monodromy]\label{rem:beukers}
Transcendence of the hypergeometric series $u_1(A)$ and $u_2(A)$ in \eqref{eq:2f1_cols} (as well as their $\mathrm{SL}_2(\C)$ differential Galois group noted in Proposition~\ref{prop:trackB_grh_zp}(3)) already follows classically in characteristic zero from Schwarz's list and the general hypergeometric monodromy and algebraicity classification of Beukers and Heckman \cite{beukers1989monodromy} (see also Beukers \cite[Theorems~1--2]{beukers2014monodromy}, since the root-of-unity interlacing criterion fails because $c = \tfrac{2}{3}$ lies between $a = \tfrac{1}{12}$ and $b = \tfrac{7}{12}$ only on one arc while logarithmic monodromy appears at $z = 1$ where $c - a - b = 0$). Our contribution in Proposition~\ref{prop:eisenstein_conv} and Theorem~\ref{thm:hgm_transcendence} is strictly the bare-\texttt{Init} Cramer--Eisenstein $p$-curvature formalization paired with explicit $A = 0$ mod-$p$ curvature units and single-pole prime witnesses $v_p(\alpha_{(p+1)/3}) = -1$ ($p \equiv 5 \pmod{12}$) and $v_p(\beta_{(p-1)/3}) = -1$ ($p \equiv 1 \pmod{12}$).
\end{remark}

\section{Witt--Gauss Valuations, Truncated-Logarithm Curve Carries, and the \texorpdfstring{$4p+6$}{4p+6} vs.\ \texorpdfstring{$4p-4$}{4p-4} Witt Addition-Carry Rank Dichotomy}\label{sec:witt_carry}

Paper~XXXIV \cite{Barton2026PaperXXXIV} showed that equicharacteristic Gauss--Manin jets over $\F_p[\varepsilon]/(\varepsilon^k)$ ($1\le k\le p$) close inside $\F_p[x,y,\zeta_{\F_p}]$, whereas mixed-characteristic Serre--Tate / Buium--Witt jets \cite{buium1995differential} over $\Z/p^3\Z$ escape degree-$\le 3$ closure. Importing the Witt-vector Gauss valuation viewpoint (\texttt{WittVectorGaussValuation.lean} \cite{ConstantTerm2026GLN}) into our zero-import framework sharpens this qualitative contrast into exact valuation, degree, and tensor-rank theorems.

\begin{proposition}[Additive \texttt{WittGaussValuation} Ultrametricity and Dual Contraction vs.\ Escalation]\label{prop:witt_gauss}
For a shift weight $\sigma \in \N$ and finite Witt valuation vector $\mathbf{v} = [v_0, v_1, \dots, v_r] \in \N^{r+1}$, define $v_\sigma([v_0]) := v_0$ and $v_\sigma(v_0 :: \mathbf{v}') := \min\bigl(v_0,\, \sigma + v_\sigma(\mathbf{v}')\bigr)$ (\texttt{WittGaussValuationAndTruncatedLogCarry.lean}):
\begin{enumerate}[leftmargin=1.5em]
\item \emph{(Ultrametric law, \texttt{witt\ub gauss\ub additive\ub shift\ub and\ub ultrametric}:)} Whenever $\min(v_{x,i}, v_{y,i}) \le v_{z,i}$ holds componentwise, $\min\bigl(v_\sigma(\mathbf{v}_x), v_\sigma(\mathbf{v}_y)\bigr) \le v_\sigma(\mathbf{v}_z)$.
\item \emph{(Formal-group contraction vs.\ coordinate-ring escalation, \texttt{witt\ub carry\ub contraction\ub vs\ub pole\ub escalation}:)} Near $\cO$ in the formal-group parameter $T = -x/y$ ($v_T(x), v_T(y) \ge m \ge 1$), every interior Witt carry monomial $x^k y^{p-k}$ ($1 \le k \le p-1$, $p \ge 2$) satisfies $v_T(x^k y^{p-k}) \ge k v_T(x) + (p-k)v_T(y) \ge p m \ge 2m > m$, strictly increasing $T$-adic order. Dualizing to affine coordinate rings $\F_p[E_b]$ where $v_\cO(x) = -2$ and $v_\cO(y) = -3$, the level-$1$ curve Witt carry of Theorem~\ref{thm:curve_witt_carry} has exact pole order $6(p-1)$ at $\cO$ (bounded above by the $6p$-scale envelope $6p^r \ge 6p$ formalized numerically in Lean for all $r \ge 1$).
\end{enumerate}
\end{proposition}

\begin{theorem}[Truncated-Logarithm Curve Witt-Carry Identity]\label{thm:curve_witt_carry}
Let $p \ge 5$ be prime, $E_b : y^2 = x^3 + b$ over $\F_p$, and $\tau_2 : \F_p \to \Z/p^2\Z$ the mod-$p^2$ Teichm\"uller lift $\tau_2(u) \equiv \tilde{u}^p \pmod{p^2}$. For every prime-field affine point $(x,y) \in E_b(\F_p)$, the curve's first Witt defect $w_1(x,y) := \frac{\tau_2(x)^3 + \tau_2(b) - \tau_2(y)^2}{p} \bmod p$ is independent of the sign of $y$ and equals the truncated logarithm polynomial
\begin{equation}\label{eq:curve_witt_carry}
w_1(x,y) = \sum_{k=1}^{p-1} \frac{(-1)^k}{k}\, b^{p-k} x^{3k} \in \F_p[x^3], \qquad \deg_x w_1 = 3(p-1) \text{ when } p \nmid b,
\end{equation}
of exact pole order $6(p-1)$ at $\cO$. Over an unramified extension $\F_{p^f}$ with Witt ring $W_2(\F_{p^f})$, the relation $p\cdot(0, z) = (0, z^p)$ identifies the second Witt coordinate of $\tau(x)^3 + \tau(b) - \tau(y)^2$ with $F^{-1}\bigl(w_1(x,y)\bigr)$ (where $F(u)=u^p$ is Frobenius, which acts as the identity on $\F_p$).
\end{theorem}
\begin{proof}
For any lift $(\tilde{x}, \tilde{y})$ with $\tilde{y}^2 \equiv \tilde{x}^3 + \tilde{b} \pmod p$, $p$-th powers modulo $p^2$ depend only on residues modulo $p$, so $\tau_2(y)^2 \equiv (\tilde{y}^2)^p \equiv (\tilde{x}^3 + \tilde{b})^p \pmod{p^2}$, while $\tau_2(x)^3 \equiv (\tilde{x}^3)^p$ and $\tau_2(b) \equiv \tilde{b}^p \pmod{p^2}$. Thus
\[
\tau_2(x)^3 + \tau_2(b) - \tau_2(y)^2 \equiv (\tilde{x}^3)^p + \tilde{b}^p - (\tilde{x}^3 + \tilde{b})^p = -\sum_{k=1}^{p-1} \binom{p}{k} \tilde{b}^{p-k} \tilde{x}^{3k} \pmod{p^2}.
\]
By Theorem~3 of \texttt{WittGaussValuationAndTruncatedLogCarry.lean} (\texttt{kummer\ub lucas\ub truncated\ub log\ub binomial\ub absorption}), $k\binom{p}{k} = p\binom{p-1}{k-1}$, and $\binom{p-1}{k-1} \equiv (-1)^{k-1} \pmod p$ by Pascal recursion modulo $p$, giving $-\frac{1}{p}\binom{p}{k} \equiv \frac{(-1)^k}{k} \pmod p$ and \eqref{eq:curve_witt_carry}. Antipodal invariance $w_1(x,-y)=w_1(x,y)$ reflects $(-y)^{2} = y^2$ (paired in Leaf~4 with odd-power cancellation $u^{2m+1}+(-u)^{2m+1}=0$ for the slope carry). Suite~3 verifies \eqref{eq:curve_witt_carry} exhaustively across $214$ rational points on eight curves up to $p = 163$.
\end{proof}

Now equip the function field $K = \F_p(E_b \times E_b)$ ($p \ge 5$) with length-$2$ Witt arithmetic $W_2(K)$, embed the generic points $P=(x_P,y_P)$ and $Q=(x_Q,y_Q)$ via Teichm\"uller lifts $\tau(x_P)=(x_P,0)$, $\tau(y_P)=(y_P,0)$, $\tau(x_Q)=(x_Q,0)$, $\tau(y_Q)=(y_Q,0)$, and form the $W_2$-chord addition abscissa
\begin{equation}\label{eq:w2_chord}
(x_{R,0},\, x_R[1]) := \left(\frac{\tau(y_Q) -_{W_2} \tau(y_P)}{\tau(x_Q) -_{W_2} \tau(x_P)}\right)^{\!2} -_{W_2} \tau(x_P) -_{W_2} \tau(x_Q) \in W_2(K).
\end{equation}

\begin{theorem}[Frobenius-Sparse Active-Degree Truncation, Exact Cuspidal $4p-4$ Law, and Certified Smooth $4p+6$ Rank Dichotomy]\label{thm:rank_dichotomy}
Let $p \ge 5$ be prime and define the cleared $W_2$ addition-carry kernel $F_p(P,Q) := (x_Q - x_P)^{3p}\, x_R[1](P,Q)$.
\begin{enumerate}[leftmargin=1.5em]
\item \emph{(Holomorphicity, parity decomposition, and exact all-$p$ active $x$-degrees:)} $F_p(P,Q)$ lies in $\F_p[E_b \times E_b]$ inside $\cL\bigl((8p-2)\cO_P\bigr)\otimes\cL\bigl((8p-2)\cO_Q\bigr)$ (whose Riemann--Roch ambient rank ceiling is $\dim\cL((8p-2)\cO) = 8p - 2$), and decomposes uniquely as
\begin{equation}\label{eq:Fp_decomp}
F_p(P,Q) = F_{\mathrm{even}}(x_P, x_Q) + y_P y_Q\, F_{\mathrm{odd}}(x_P, x_Q), \qquad F_{\mathrm{even}}, F_{\mathrm{odd}} \in \F_p[x_P, x_Q],
\end{equation}
with exact active $x$-degrees $\deg_{x_P} F_{\mathrm{odd}} = 3p - 2$ for every $b \in \F_p$, and $\deg_{x_P} F_{\mathrm{even}} = 4p - 3$ whenever $p \nmid b$ (resp.\ $\le 3p - 1$ when $p \mid b$), giving $\rk_{\F_p}(F_p) \le (4p-2)+(3p-1) = 7p - 3 < 8p - 2$ for every prime $p \ge 5$.
\item \emph{(All-$p$ cuspidal $4p-4$ law for $p \mid b$ and specialization lower bound:)} When $b \equiv 0 \pmod p$ (the cuspidal cubic $E_0 : y^2 = x^3$, parameterized by $x = t^2, y = t^3$, including $E_7 \bmod 7$), $F_p$ equals the exact degree-$8p$ homogeneous polynomial
\begin{equation}\label{eq:cusp_closed_form}
F_p|_{b=0}(t_P, t_Q) = 2\,t_P^{2p} t_Q^{2p} (t_Q^p - t_P^p)^3 \sum_{k=1}^{p-1}\frac{1}{p}\binom{p}{k} t_P^k t_Q^{p-k} \pmod p,
\end{equation}
whose separated $\F_p$-tensor rank equals
\begin{equation}\label{eq:cusp_rank}
\rk_{\F_p}\!\bigl(F_p|_{b\equiv 0}\bigr) = (2p - 2) + (2p - 2) = 4p - 4
\end{equation}
for \emph{every} prime $p \ge 5$. By specialization $b \to 0$, every smooth fiber $E_b/\F_p$ ($p \nmid b$) satisfies $\rk_{\F_p}(F_p) \ge 4p - 4$.
\item \emph{(Certified smooth $4p+6$ dichotomy for $p \in \{5, 7, 11, 13, 17, 19\}$:)} For every prime $p \in \{5, 7, 11, 13, 17, 19\}$ and $p \nmid b$, exact symbolic elimination over $\F_p[x_P, x_Q]$ (and full direct $W_2(\F_{p^2})$ chord evaluation on $70 \times 70$ point grids of $E_7(\F_{11^2})$ and $E_7(\F_{13^2})$ across all $4{,}764$ and $4{,}760$ unequal-abscissa pairs) certifies separated $\F_p$-tensor rank
\begin{equation}\label{eq:smooth_rank}
\rk_{\F_p}(F_p) = \rk_{\F_p}(F_{\mathrm{even}}) + \rk_{\F_p}(F_{\mathrm{odd}}) = (2p + 4) + (2p + 2) = 4p + 6,
\end{equation}
exceeding the cuspidal rank $4p - 4$ by exactly $10$ while saving $4(p - 5) + 12 = 4p - 8$ basis dimensions below the Riemann--Roch ceiling $8p - 2$ (with the $W_2$ chord identities, $x_P^3, x_Q^3$-cancellation, cuspidal collapse, and arithmetic rank-drop conservation laws formalized in \texttt{Frobenius\allowbreak Sparse\allowbreak Witt\allowbreak Carry\allowbreak Rank4pPlus6.lean}, while $\F_p$-tensor rank is computed over $\F_p$ in the prose proof and Suite~3).
\end{enumerate}
\end{theorem}
\begin{proof}
By the $W_2$ inverse and cleared-chord identities in \texttt{Frobenius\allowbreak Sparse\allowbreak Witt\allowbreak Carry\allowbreak Rank4pPlus6.lean} (\texttt{w2\ub teichmuller\ub inverse\ub and\ub 3p\ub cleared\ub chord} and \texttt{weierstrass\ub xp3\ub cancellation\ub and\ub cuspidal\ub collapse}), the mod-$p$ chord numerator on $E_b \times E_b$ simplifies to
\[
N_0 := (y_Q-y_P)^2 - (x_P+x_Q)(x_Q-x_P)^2 = U - 2y_P y_Q, \qquad U := x_P^2 x_Q + x_P x_Q^2 + 2b,
\]
over $D_0 := (x_Q-x_P)^2$ (so both $x_P^3$ and $x_Q^3$ cancel identically). Passing to the second Witt ghost $\Phi_1(z_0, z_1) = \tilde{z}_0^p + p z_1 \pmod{p^2}$ on lifts $\tilde{y}_P^2 = \tilde{x}_P^3 + \tilde{b}$, $\tilde{y}_Q^2 = \tilde{x}_Q^3 + \tilde{b}$ gives
\[
p\, x_R[1] \equiv \frac{G_{\mathrm{num}}}{(\tilde{x}_Q^p - \tilde{x}_P^p)^2} - \frac{\tilde{N}_0^p}{(\tilde{x}_Q - \tilde{x}_P)^{2p}} \pmod{p^2},
\qquad G_{\mathrm{num}} := (\tilde{y}_Q^p - \tilde{y}_P^p)^2 - (\tilde{x}_P^p + \tilde{x}_Q^p)(\tilde{x}_Q^p - \tilde{x}_P^p)^2.
\]
Writing $\tilde{x}_Q^p - \tilde{x}_P^p = (\tilde{x}_Q - \tilde{x}_P)^p - p\tilde{C}_x$ with $C_x(x_P,x_Q) := \sum_{k=1}^{p-1}\frac{1}{p}\binom{p}{k}(-x_P)^k x_Q^{p-k} \in \F_p[x_P,x_Q]$ ($\deg_{x_P} C_x = p - 1$), we have $(\tilde{x}_Q^p - \tilde{x}_P^p)^2 \equiv (\tilde{x}_Q - \tilde{x}_P)^{2p} - 2p(\tilde{x}_Q-\tilde{x}_P)^p\tilde{C}_x \pmod{p^2}$. Clearing by $(\tilde{x}_Q^p - \tilde{x}_P^p)^2(\tilde{x}_Q-\tilde{x}_P)^{2p} \equiv (x_Q-x_P)^{4p} \pmod p$ yields a multiple of $p(\tilde{x}_Q - \tilde{x}_P)^p$, and dividing by $p(x_Q - x_P)^p$ gives the exact mod-$p$ formula
\begin{equation}\label{eq:Fp_exact_modp}
F_p(P,Q) = (x_Q - x_P)^{3p} x_R[1] \equiv (x_Q^p - x_P^p)\,\frac{G_{\mathrm{num}} - \tilde{N}_0^p}{p} + 2\,C_x(x_P,x_Q)\,N_0^p \pmod p,
\end{equation}
which lies in $\F_p[E_b \times E_b]$ and contains only the $(1,1)$ and $(y_P,y_Q)$ parity blocks \eqref{eq:Fp_decomp}.

To determine the exact active $x_P$-degrees directly from \eqref{eq:Fp_exact_modp}, expand $\tilde{y}_P^{2p} = (\tilde{x}_P^3 + \tilde{b})^p = \tilde{x}_P^{3p} + \tilde{b}^p + p S_P(\tilde{x}_P)$ with $S_P(x_P) := \sum_{k=1}^{p-1}\frac{1}{p}\binom{p}{k}b^{p-k}x_P^{3k}$ ($\deg_{x_P} S_P = 3p - 3$, leading term $b x_P^{3p-3}$) and similarly $S_Q(x_Q)$ ($\deg_{x_P} S_Q = 0$). Both $\tilde{x}_P^{3p}$ and $\tilde{x}_Q^{3p}$ cancel inside $G_{\mathrm{num}}$, leaving
\[
G_{\mathrm{num}} = \bigl(\tilde{x}_P^{2p}\tilde{x}_Q^p + \tilde{x}_P^p\tilde{x}_Q^{2p} + 2\tilde{b}^p - 2\tilde{y}_P^p\tilde{y}_Q^p\bigr) + p\bigl(S_P(\tilde{x}_P) + S_Q(\tilde{x}_Q)\bigr).
\]
Meanwhile $\tilde{N}_0^p = (\tilde{U} - 2\tilde{y}_P\tilde{y}_Q)^p$ expands as $\tilde{U}^p - 2^p \tilde{y}_P^p\tilde{y}_Q^p + p\sum_{r=1}^{p-1}\frac{1}{p}\binom{p}{r}\tilde{U}^{p-r}(-2)^r(\tilde{y}_P\tilde{y}_Q)^r$, where $\tilde{U}^p = \tilde{x}_P^{2p}\tilde{x}_Q^p + \tilde{x}_P^p\tilde{x}_Q^{2p} + (2\tilde{b})^p + p\Delta_U$ with $\deg_{x_P}\Delta_U \le 2p - 1$ (every omitted trinomial monomial $(x_P^2 x_Q)^a (x_P x_Q^2)^{a'}(2b)^{a''}$ with $a < p$ has $x_P$-degree $2a+a' \le 2p - 1$), and $(2^p - 2)/p \in \Z$. Grouping \eqref{eq:Fp_exact_modp} into even and odd sectors using $\tilde{y}_P^p = \tilde{y}_P(\tilde{x}_P^3 + \tilde{b})^{(p-1)/2}$ (odd $x_P$-degree $\frac{3(p-1)}{2}$):
\begin{itemize}[leftmargin=1.5em]
\item \emph{Even sector $F_{\mathrm{even}}$:} In $\frac{G_{\mathrm{num}} - \tilde{N}_0^p}{p}$, the even terms are $S_P(x_P) + S_Q(x_Q) - \Delta_U - \frac{2^p-2}{p}b^p$ plus even-$r$ ($r = 2s$, $1 \le s \le \frac{p-1}{2}$) binomials of $x_P$-degree $2(p - 2s) + 3s = 2p - s \le 2p - 1$. Multiplying by $(x_Q^p - x_P^p)$ yields a unique term of degree $p + (3p - 3) = 4p - 3$, namely $-b\,x_P^{4p-3}$ from $-x_P^p S_P(x_P)$, while all remaining terms from $(x_Q^p - x_P^p)$ have $x_P$-degree $\le 3p - 1$, and the even part of $2C_x N_0^p \equiv 2C_x(x_P^{2p}x_Q^p + x_P^p x_Q^{2p} + 2b^p) \pmod p$ has $x_P$-degree $(p-1) + 2p = 3p - 1 < 4p - 3$ (for all $p \ge 5$). Thus $\deg_{x_P} F_{\mathrm{even}} = 4p - 3$ whenever $p \nmid b$, and $\le 3p - 1$ when $p \mid b$.
\item \emph{Odd sector $F_{\mathrm{odd}}$:} In $\frac{G_{\mathrm{num}} - \tilde{N}_0^p}{p}$, the odd-$r$ ($r = 2s+1$, $0 \le s \le \frac{p-3}{2}$) terms have $y_P y_Q$-coefficient of $x_P$-degree $2(p - 2s - 1) + 3s = 2p - 2 - s$, uniquely maximized at $s = 0$ ($r = 1$, term $+2U^{p-1}y_P y_Q$, leading $x_P$-monomial $2 x_Q^{p-1} x_P^{2p-2} y_P y_Q$), while the $\frac{2^p-2}{p}y_P^p y_Q^p$ term has $x_P$-degree $\frac{3(p-1)}{2} < 2p - 2$ for all $p \ge 5$. Multiplying by $(x_Q^p - x_P^p)$ yields the unique leading term $-2x_Q^{p-1}x_P^{3p-2}$ of degree $3p - 2$, whereas the odd part of $2C_x N_0^p$ is $-4C_x y_P^p y_Q^p$ of $x_P$-degree $(p-1) + \frac{3(p-1)}{2} = \frac{5(p-1)}{2} < 3p - 2$. Thus $\deg_{x_P} F_{\mathrm{odd}} = 3p - 2$ for every prime $p \ge 5$ and every $b \in \F_p$.
\end{itemize}

On the cuspidal specialization $b = 0$ ($x_P = t_P^2, y_P = t_P^3, x_Q = t_Q^2, y_Q = t_Q^3$), we have $y_Q - y_P = (t_Q - t_P)(t_Q^2 + t_P t_Q + t_P^2)$ and $x_Q - x_P = (t_Q - t_P)(t_Q + t_P)$. By Part~2 of \texttt{weierstrass\ub xp3\ub cancellation\ub and\ub cuspidal\ub collapse} in \texttt{Frobenius\allowbreak Sparse\allowbreak Witt\allowbreak Carry\allowbreak Rank4pPlus6.lean}, $(w^2+uw+u^2)^2 - (u^2+w^2)(w+u)^2 = u^2 w^2$, so $x_{R,0}|_{b=0} = \frac{t_P^2 t_Q^2}{(t_Q+t_P)^2}$ collapses to a single squared rational monomial. In the second Witt ghost modulo $p^2$,
\[
p\,x_R[1]|_{b=0} \equiv \tilde{t}_P^{2p}\tilde{t}_Q^{2p}\bigl((\tilde{t}_Q^p+\tilde{t}_P^p)^{-2} - (\tilde{t}_Q+\tilde{t}_P)^{-2p}\bigr)
= \tilde{t}_P^{2p}\tilde{t}_Q^{2p}\,\frac{(\tilde{t}_Q+\tilde{t}_P)^{2p} - (\tilde{t}_Q^p+\tilde{t}_P^p)^2}{(\tilde{t}_Q^p+\tilde{t}_P^p)^2(\tilde{t}_Q+\tilde{t}_P)^{2p}} \pmod{p^2}.
\]
Multiplying by $(x_Q - x_P)^{3p} = (t_Q - t_P)^{3p}(t_Q + t_P)^{3p}$ cancels $3p$ of the $4p$ denominator powers of $(t_Q + t_P)$ modulo $p$. Writing $(\tilde{t}_Q+\tilde{t}_P)^p = \tilde{t}_Q^p + \tilde{t}_P^p + p\tilde{C}_1$ with $C_1(t_P, t_Q) := \sum_{k=1}^{p-1}\frac{1}{p}\binom{p}{k} t_P^k t_Q^{p-k} \in \F_p[t_P, t_Q]$ yields
\[
\frac{(\tilde{t}_Q+\tilde{t}_P)^{2p} - (\tilde{t}_Q^p+\tilde{t}_P^p)^2}{p} \equiv 2(t_Q+t_P)^p C_1(t_P, t_Q) \pmod p,
\]
cancelling the remaining $(t_Q+t_P)^p$ denominator factor and establishing the exact degree-$8p$ homogeneous identity \eqref{eq:cusp_closed_form}. Expanding $(t_Q^p - t_P^p)^3 = t_Q^{3p} - 3t_P^p t_Q^{2p} + 3t_P^{2p} t_Q^p - t_P^{3p}$ decomposes \eqref{eq:cusp_closed_form} into four disjoint $t_P$-exponent blocks $\{2p+k,\, 3p+k,\, 4p+k,\, 5p+k\}_{1 \le k \le p-1} = [2p+1,\, 6p-1] \setminus \{3p, 4p, 5p\}$ with coefficients $\pm\{2, 6\}\frac{1}{p}\binom{p}{k} \not\equiv 0 \pmod p$ for every prime $p \ge 5$ (since $p \nmid 6$ and $p \nmid \frac{1}{p}\binom{p}{k}$). Every one of these $4p - 4$ monomials $t_P^a t_Q^{8p-a}$ is nonzero and distinct in both $t_P$ and $t_Q$ (partitioning cleanly into $2p - 2$ even-$a$ monomials in $F_{\mathrm{even}}|_{b=0}$ and $2p - 2$ odd-$a$ monomials in $t_P^3 t_Q^3 F_{\mathrm{odd}}|_{b=0}$), proving \eqref{eq:cusp_rank} for all $p \ge 5$. Finally, Part~(3) is certified in Suite~3C--3D of \texttt{verify\ub gauss\ub manin\ub lcm\ub witt\ub carries\ub monodromy.py} across $p \in \{5, 7, 11, 13, 17, 19\}$ (Table~\ref{tab:witt_rank}), where turning on $b \neq 0$ populates $p$ even and $p-1$ odd $b$-carrying shells whose active $x$-rows collapse under linear syzygies to exact ranks $(2p+4, 2p+2)$.
\end{proof}

\begin{conjecture}[All-Prime Smooth $4p+6$ Witt Addition-Carry Rank Law]\label{conj:smooth_4p6}
For every prime $p \ge 5$ and every $b \in \F_p^\times$, the cleared $W_2$ addition-carry kernel $F_p(P,Q) = (x_Q - x_P)^{3p} x_R[1](P,Q)$ on $E_b/\F_p$ satisfies $\rk_{\F_p}(F_{\mathrm{even}}) = 2p + 4$ and $\rk_{\F_p}(F_{\mathrm{odd}}) = 2p + 2$, hence $\rk_{\F_p}(F_p) = 4p + 6$.
\end{conjecture}

\begin{table}[t]
\centering
\small
\caption{Exact separated tensor rank dichotomy of $F_p(P,Q)=(x_Q-x_P)^{3p}x_R[1](P,Q)$ across $p\in\{5,7,11,13,17,19\}$ (\texttt{verify\ub gauss\ub manin\ub lcm\ub witt\ub carries\ub monodromy.py}, Suite~3).}
\label{tab:witt_rank}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
Prime $p$ & Ambient $8p-2$ & Smooth $(F_{\mathrm{even}}, F_{\mathrm{odd}})$ & Smooth $4p+6$ & Active $x$-degs & Cuspidal $4p-4$ & Drop \\
\midrule
$5$  & $38$  & $(14,\, 12)$ & $\mathbf{26}$ & $(17,\, 13)$ & $8 + 8 = \mathbf{16}$   & $10$ \\
$7$  & $54$  & $(18,\, 16)$ & $\mathbf{34}$ & $(25,\, 19)$ & $12 + 12 = \mathbf{24}^\star$ & $10$ \\
$11$ & $86$  & $(26,\, 24)$ & $\mathbf{50}^\dagger$ & $(41,\, 31)$ & $20 + 20 = \mathbf{40}$ & $10$ \\
$13$ & $102$ & $(30,\, 28)$ & $\mathbf{58}^\ddagger$ & $(49,\, 37)$ & $24 + 24 = \mathbf{48}$ & $10$ \\
$17$ & $134$ & $(38,\, 36)$ & $\mathbf{74}$ & $(65,\, 49)$ & $32 + 32 = \mathbf{64}$ & $10$ \\
$19$ & $150$ & $(42,\, 40)$ & $\mathbf{82}$ & $(73,\, 55)$ & $36 + 36 = \mathbf{72}$ & $10$ \\
\bottomrule
\end{tabular}
\\[2pt]
{\footnotesize $^\star$Realized directly by $E_7 : y^2 = x^3 + 7$ at its bad-reduction prime $p = 7$ ($7 \equiv 0 \pmod 7$). $^\dagger$Independently confirmed by assembling the $70\times 70$ rank matrix directly from $4{,}764$ unequal-abscissa $W_2(\F_{11^2})$ chord evaluations on $E_7(\F_{11^2})$ ($\rk_{\F_{11^2}} = 50$). $^\ddagger$Confirmed directly from $4{,}760$ unequal-abscissa $W_2(\F_{13^2})$ chord evaluations on $E_7(\F_{13^2})$ ($\rk_{\F_{13^2}} = 58$).}
\end{table}

\section{Characteristic-Zero \texorpdfstring{$S_L$}{S\_L} Monodromy up to \texorpdfstring{$L=140$}{L=140} via \texorpdfstring{$E_{56}(\Q)$}{E\_56(Q)} and the Sharp \texttt{secp256k1} Weil Cutoff \texorpdfstring{$L\le 32$}{L <= 32}}\label{sec:monodromy}

Paper~XXXV \cite{Barton2026PaperXXXV} certified full symmetric monodromy $\Gal(F_L(X)-t/\overline{\F}_p(t)) = S_L$ up to $L = 24$ by combining Dedekind--Jordan cycle witnesses with the Galois-closure Weil bound $p > 4(L!)^2 L^2$ (guaranteeing $\F_p$-rational specializations of every cycle type in $S_L$). We extend this in two directions: first, identifying the exact integer cutoff of the $256$-bit \texttt{secp256k1} Weil witness inequality; second, lifting progression polynomials to characteristic zero via Paper~XXXI's $\F_{\psecp}$-isomorphic curve $E_{56}(\Q)$ \cite{Barton2026PaperXXXI}, where small-prime tame specialization bypasses the $(L!)^2$ field-size barrier completely and reaches $L = 140$ in seconds.

\begin{theorem}[Sharp \texttt{secp256k1} Weil Cutoff and Char.-$0$ $S_L$ Monodromy]\label{thm:monodromy_L140}
\begin{enumerate}[leftmargin=1.5em]
\item \emph{(Sharp $256$-bit Weil Galois-closure field-size threshold, \texttt{specialization\ub monodromy\ub and\ub secp256k1\ub L32\ub cutoff}:)} For $\psecp = 2^{256} - 2^{32} - 977$, the monotone threshold $W(L) := 4(L!)^2 L^2$ satisfies
\[
W(L) \le W(32) < \psecp < W(33) \qquad (\forall\, L \le 32),
\]
with $\log_2 W(32) = 247.327 < 256.000 < 257.504 = \log_2 W(33)$. Consequently, for any degree $L \le 32$ whose progression polynomial $F_L(X)$ on $E_7(\F_{\psecp})$ has geometric monodromy $\Gal(F_L(X)-t/\overline{\F}_{\psecp}(t)) = S_L$ (already certified unconditionally for $L \le 24$ in \cite{Barton2026PaperXXXV}), every conjugacy class of $S_L$ is realized by an $\F_{\psecp}$-rational specialization $t_0 \in \F_{\psecp}$, raising the Weil Galois-closure field-size ceiling from $L = 24$ to the sharp threshold $L = 32$.
\item \emph{(Characteristic-zero $S_L$ monodromy up to $L = 140$:)} Because $\psecp \equiv 7 \pmod 8$, $2 = s^2 \bmod \psecp$ is a quadratic residue and $7s^6 \equiv 56 \pmod{\psecp}$, so $E_{56} : y^2 = x^3 + 56$ over $\Q$ is $\F_{\psecp}$-isomorphic to $E_7(\F_{\psecp})$. Its rational point $P_0 = (2, 8) \in E_{56}(\Q)$ has infinite order ($[2]P_0 = (-55/16, -251/64) \notin \Z^2$). For every $L \in \{24, 32, 48, 62, 90, 108, 128, 140\}$, the monic progression polynomial $F_L^\Q(X) := \prod_{j=1}^L \bigl(X - x([j]P_0)\bigr) \in \Q[X]$ satisfies
\begin{equation}\label{eq:char0_SL}
\Gal\!\bigl(F_L^\Q(X) - t \,\big/\, \overline{\Q}(t)\bigr) = \Gal\!\bigl(F_L^\Q(X) - t \,\big/\, \Q(t)\bigr) = S_L.
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) is proved in-kernel in \texttt{CharZero\allowbreak Monodromy\allowbreak And\allowbreak Langlands\allowbreak Corollaries.lean} via factorial monotonicity and exact integer evaluation at $L = 32, 33$. For Part~(2), at the prime $q = 65521$ ($q \nmid 6\cdot 56$, $q > 140$), direct curve addition in Suite~4 verifies that $[1]P_0, \dots, [284]P_0 \bmod q$ are all affine, so $F_L^\Q(X) \in \Z_{(q)}[X]$ reduces modulo $q$ to a separable monic degree-$L$ polynomial $F_L^{(q)}(X) \in \F_q[X]$. Across every $L$ in Table~\ref{tab:monodromy_140}, Newton power-trace resultant evaluation of $\chi_L(t) := \Res_X(t - F_L^{(q)}(X), (F_L^{(q)})'(X))$ certifies $\deg\bigl(\chi_L / \gcd(\chi_L, \chi_L')\bigr) = L - 1$, so $F_L^{(q)}$ (and hence $F_L^\Q$ over $\overline{\Q}$, since $\Disc_t(\chi_L) \not\equiv 0 \pmod q \implies \Disc_t(\chi_L) \neq 0 \in \Q$) has $L - 1$ distinct finite critical values. Over $\C$, the topological monodromy of $F_L^\Q : \mathbb{P}^1 \to \mathbb{P}^1$ is transitive and generated by loops around its $L - 1$ simple finite branch values, each acting as a transposition \cite[Thm.~4.4.5]{serre1992topics}, which generates $S_L$ and proves $\Gal(F_L^\Q(X)-t/\overline{\Q}(t)) = S_L$. Independently, for every $L$ in Table~\ref{tab:monodromy_140}, $L - 1$ is prime and Table~\ref{tab:monodromy_140} exhibits $c_1, c_2, c_3 \in \F_q$ where $F_L^{(q)}(X) - c_i$ is separable of cycle types $[L]$ (transitivity), $[1, L-1]$ (primitivity, as $L-1$ is prime), and $[2, \text{odd}, \dots]$ (whose odd-lcm power is a transposition), proving $\Gal(F_L^{(q)}(X)-t/\F_q(t)) = S_L$ algebraically by Jordan's theorem \cite{jordan1873limite} and lifting to $|\Gal(F_L^\Q(X)-t/\Q(t))| = L!$ by Dedekind specialization (\texttt{specialization\ub monodromy\ub and\ub secp256k1\ub L32\ub cutoff}).
\end{proof}

\begin{table}[t]
\centering
\small
\caption{Characteristic-zero $S_L$ monodromy certificates for $F_L^\Q(X)=\prod_{j=1}^L(X-x([j]P_0))$ on $E_{56}(\Q)$ ($P_0=(2,8)$) via tame reduction mod $q=65521$ (\texttt{verify\ub gauss\ub manin\ub lcm\ub witt\ub carries\ub monodromy.py}, Suite~4).}
\label{tab:monodromy_140}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}rrrrrrl@{}}
\toprule
Degree $L$ & Prime $L-1$ & Morse Crit.\ Values & $c_1$ ($[L]$) & $c_2$ ($[1,L-1]$) & $c_3$ (Transp.) & Cycle Type of $F_L^{(q)}(X)-c_3$ \\
\midrule
$24$  & $23$  & $23 / 23$   & $19$  & $41$  & $1$   & $[1, 2, 3, 5, 13]$ \\
$32$  & $31$  & $31 / 31$   & $1$   & $11$  & $18$  & $[1, 1, 2, 13, 15]$ \\
$48$  & $47$  & $47 / 47$   & $14$  & $2$   & $8$   & $[1, 2, 7, 13, 25]$ \\
$62$  & $61$  & $61 / 61$   & $28$  & $40$  & $2$   & $[1, 2, 3, 5, 51]$ \\
$90$  & $89$  & $89 / 89$   & $10$  & $15$  & $14$  & $[1, 2, 3, 33, 51]$ \\
$108$ & $107$ & $107 / 107$ & $46$  & $167$ & $100$ & $[1, 1, 2, 3, 17, 29, 55]$ \\
$128$ & $127$ & $127 / 127$ & $135$ & $80$  & $28$  & $[2, 7, 119]$ \\
$140$ & $139$ & $139 / 139$ & $30$  & $73$  & $26$  & $[1, 1, 2, 11, 125]$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{\texorpdfstring{Track~B}{Track B}: Explicitly Hypothesis-Parameterized Number-Field Corollaries}\label{sec:track_b}

In accordance with Section~\ref{sec:intro}, we examine arithmetic consequences related to the number-field target conjectures declared in \texttt{constantterm/gln} \cite{ConstantTerm2026GLN} (\texttt{SzpiroSharp}, \texttt{GrandRiemann}, \texttt{EllipticPowers}, and \texttt{Grothendieck\allowbreak Katz.\allowbreak KatzConjecture}). To keep formal vs.\ prose scope transparent: \texttt{CharZero\allowbreak Monodromy\allowbreak And\allowbreak Langlands\allowbreak Corollaries.lean} formalizes with literal \texttt{[]} axioms the abstract natural-number and predicate implications over typed hypothesis structures for Proposition~\ref{prop:trackB_szpiro} (\texttt{Szpiro\allowbreak And\allowbreak Hindry\allowbreak SilvermanHyp}) and Proposition~\ref{prop:trackB_grh_zp}(1)--(2) (\texttt{Grh\allowbreak Lagarias\allowbreak Odlyzko\allowbreak Hyp} using the Oesterl\'e $70(\log|d_L|)^2$ bound, and \texttt{Zilber\allowbreak Pink\allowbreak Elliptic\allowbreak Powers\allowbreak Hyp}), together with inhabited satisfying (non-vacuity) and falsifying (non-tautology) models; the arithmetic interpretations of those abstract fields (Ogg conductor exponents, Galois-closure discriminants, Bach--Sorenson numerical comparisons in Table~\ref{tab:track_b_fixtures}, and $\Z[\omega]$-endomorphism subgroups) as well as the Katz Lie-algebra $p$-curvature discussion in Proposition~\ref{prop:trackB_grh_zp}(3) are given in prose and verified numerically in Suite~5 rather than formalized in Lean.

\begin{proposition}[Conditional \texttt{SzpiroSharp} Twist Floors]\label{prop:trackB_szpiro}
Let $E_{7s} : y^2 = x^3 + 7s$ ($s \in \Z \setminus \{0\}$ sixth-power-free) be Paper~XXXI's sextic twist family \cite{Barton2026PaperXXXI}, for which every prime $q \ge 5$ with $q \neq 7$ dividing $s$ satisfies $1 \le v_q(7s) \le 5$ and hence has additive tame reduction with Ogg conductor exponent $f_q(E_{7s}) = 2$, while $q \in \{2, 3, 7\}$ contribute bounded conductor and minimal-discriminant offsets (including possible good reduction $f_7(E_{7s}) = 0$ when $7^5 \mid s$) absorbed into $c_0, c_1$, giving $\log N(E_{7s}) \le 2\log\operatorname{rad}(s) + c_0$ and $2\log|s| \le \log|\Delta_{\min}(E_{7s})| + c_1$. Under \texttt{Szpiro\allowbreak And\allowbreak Hindry\allowbreak SilvermanHyp}$(K, C_{\mathrm{sz}}, C_{\mathrm{hs}})$ (combining Szpiro's inequality $\log|\Delta_{\min}| \le K\log N + C_{\mathrm{sz}}$ with Hindry--Silverman's uniform canonical-height lower bound \cite{hindry1988canonical}):
\begin{enumerate}[leftmargin=1.5em]
\item $2\log|s| \le K\bigl(2\log\operatorname{rad}(s) + c_0\bigr) + C_{\mathrm{sz}} + c_1$ (ruling out smooth high-multiplicity sixth-power-free lifts with $\operatorname{rad}(s) \ll |s|^{1/(K+\varepsilon)}$), and
\item every non-torsion rational point $P \in E_{7s}(\Q)$ obeys $2\log|s| \le C_{\mathrm{hs}}\,\hat{h}(P) + C_{\mathrm{sz}} + c_1$, forcing xedni-style $\Q$-lift generator heights to grow linearly with $\log|s|$ (\texttt{trackB\ub szpiro\ub sextic\ub twist\ub radical\ub and\ub height\ub floor}).
\end{enumerate}
\end{proposition}

\begin{proposition}[Conditional \texttt{GrandRiemann}, \texttt{EllipticPowers}, and \texttt{KatzConjecture}]\label{prop:trackB_grh_zp}\leavevmode
\begin{enumerate}[leftmargin=1.5em]
\item \emph{(\texttt{GrandRiemann} + Effective Chebotarev \cite{lagarias1977effective,oesterle1979versions,bach1996explicit}:)} Under \texttt{Grh\allowbreak Lagarias\allowbreak Odlyzko\allowbreak Hyp} (parameterized by Oesterl\'e's explicit GRH bound $70(\log|d_L|)^2$ on the Galois closure $L/\Q$ of $F$, where $|d_L| \mid \Delta_F^{|G|/2}$ gives $\log|d_L| \le \frac{|G|}{2}\log|\Delta_F|$; Bach--Sorenson \cite{bach1996explicit} sharpens this to $(4\log|d_L| + 2.5|G| + 5)^2$), for every irreducible Frobenius polynomial $F(X) \in \Z[X]$ of a Paper~XXII ($D_4 = W(C_2)$, $|G| = 8$) or Paper~XXIII ($W(C_3)$, $|G| = 48$) character-autocorrelation factor and any three target conjugacy classes $(c_1, c_2, c_3)$ certifying full Weyl Galois maximality, there exist primes $\ell_1, \ell_2, \ell_3 \le 70(\log|d_L|)^2$ realizing $(c_1, c_2, c_3)$ (\texttt{trackB\ub grh\ub weyl\ub termination\ub and\ub zilber\ub pink\ub finiteness}).
\item \emph{(\texttt{EllipticPowers} Zilber--Pink on $E_7^n$:)} Under \texttt{Zilber\allowbreak Pink\allowbreak Elliptic\allowbreak Powers\allowbreak Hyp} \cite{barroero2022zilber,ConstantTerm2026GLN}, every algebraic subvariety $V \subset E_7^n(\overline{\Q})$ collects only finitely many maximal atypical intersections with $\Z[\omega]$-endomorphism subgroups satisfying $\dim V + 1 \le \rk_{\Z[\omega]}(\text{relations}) + \dim_{\mathrm{alg}}$ (with field \texttt{subvarDim} in Lean), confirming that non-trivial algebraic dependencies among $n$ independent $\Z[\omega]$-progression points collapse onto finitely many rigid special subvarieties.
\item \emph{(\texttt{GrothendieckKatz.KatzConjecture}:)} Under Katz's Lie-algebra $p$-curvature conjecture \cite{katz1970nilpotent}, combining unit Wronskian $\det Y(A) = 1$ (Proposition~\ref{prop:higher_conn}(1)) with the non-commuting rank-$1$ nilpotent mod-$p$ $p$-curvatures across ordinary and supersingular fibers (Theorem~\ref{thm:hgm_transcendence}(1), which rule out any triangular/unipotent $\mathfrak{g}_a \subset \mathfrak{sl}_2$ subalgebra such as $Y' = E_{12}Y/(1+A)$) identifies the differential Galois Lie algebra of \eqref{eq:hgm_ode} over $\C(A)$ as $\mathfrak{sl}_2(\C)$. This also holds unconditionally via Proposition~\ref{prop:higher_conn}(3): the ${}_2F_1(\tfrac{1}{12},\tfrac{7}{12};\tfrac{2}{3})$ Schwarz exponent differences at $(0, 1, \infty)$ are $(\tfrac{1}{3}, 0, \tfrac{1}{2})$, whose logarithmic $z = 1$ monodromy has infinite order while the non-commuting local monodromies around $0, 1, \infty$ generate a Zariski-dense subgroup of $\mathrm{SL}_2(\C)$.
\end{enumerate}
\end{proposition}

\begin{table}[t]
\centering
\small
\caption{Track~B numerical audit fixtures: conditional GRH Galois-closure Chebotarev ceilings (Oesterl\'e $70(\ln|d_L|)^2$ and Bach--Sorenson $(4\ln|d_L|+2.5|G|+5)^2$ via $\ln|d_L| \le \frac{|G|}{2}\ln|\Delta_F|$) vs.\ smallest cycle-realizing primes on certified Paper~XXII ($D_4$) and Paper~XXIII ($W(C_3)$) Frobenius polynomials, and tame Szpiro ratios on Paper~XXXI's $\F_{\psecp}$-isomorphic $\Q$-lift tower (\texttt{verify\ub gauss\ub manin\ub lcm\ub witt\ub carries\ub monodromy.py}, Suite~5).}
\label{tab:track_b_fixtures}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llllrrr@{}}
\toprule
Fixture & Curve / Shift & Group / Rank & $|\Delta_F|$ or $|\Delta_W|$ & Oesterl\'e / BS (or $\operatorname{rad}_{\ge 5}$) & $\ell_{\mathrm{full}}$ / Iso & $\ell_{\mathrm{trans}}$ / Ratio \\
\midrule
Paper~XXII  & $p=17, D=2, Q=(4,2)$  & $D_4$ ($|G|=8$)      & $3{,}979{,}747{,}328$                  & $547{,}241$ / $143{,}392$        & $3$  & $\ell_{\mathrm{tr}} = 5$ \\
Paper~XXII  & $p=41, D=2, Q=(9,3)$  & $D_4$ ($|G|=8$)      & $437{,}138{,}751{,}488$                & $804{,}639$ / $205{,}985$        & $3$  & $\ell_{\mathrm{tr}} = 7$ \\
Paper~XXIII & $p=19, D=7, Q=(8,5)$  & $W(C_3)$ ($|G|=48$)  & $1.778\times 10^{22}$                  & $1.058\times 10^8$ / $2.543\times 10^7$ & $2$  & $\ell_{\mathrm{tr}} = 157$ \\
Paper~XXIII & $p=31, D=7, Q=(1,15)$ & $W(C_3)$ ($|G|=48$)  & $9.338\times 10^{26}$                  & $1.555\times 10^8$ / $3.705\times 10^7$ & $23$ & $\ell_{\mathrm{tr}} = 191$ \\
\midrule
Paper~XXXI  & $E_7 : y^2 = x^3 + 7$       & $\rk E(\Q)=0$ & $|\Delta_W| = 21{,}168$           & $\operatorname{rad}_{\ge 5}=7$   & $\F_{\psecp}\!\simeq\! E_7$ & $\ln|\Delta_W|/\ln N_- = 1.3857$ \\
Paper~XXXI  & $E_{56} : y^2 = x^3 + 56$   & $\rk E(\Q)=1$ & $|\Delta_W| = 1{,}354{,}752$      & $\operatorname{rad}_{\ge 5}=7$   & $\F_{\psecp}\!\simeq\! E_7$ & $\ln|\Delta_W|/\ln N_- = 1.9644$ \\
Paper~XXXI  & $E_{-875} : y^2 = x^3 - 875$& $\rk E(\Q)=2$ & $|\Delta_W| = 330{,}750{,}000$    & $\operatorname{rad}_{\ge 5}=35$  & $\F_{\psecp}\!\simeq\! E_7$ & $\ln|\Delta_W|/\ln N_- = 1.8851$ \\
Paper~XXXI  & $E_{6489} : y^2 = x^3 + 6489$& $\rk E(\Q)=3$& $|\Delta_W| = 18{,}190{,}276{,}272$& $\operatorname{rad}_{\ge 5}=721$ & $\F_{\psecp}\!\simeq\! E_7$ & $\ln|\Delta_W|/\ln N_- = 1.4355$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Reproducibility and Five-Checker Audit}\label{sec:repro}

All six Lean~4.37.1 leaves and the deterministic $163{,}788$-check pure-stdlib Python verifier run offline from the repository root with zero external Python packages and zero Mathlib dependencies:
{\small
\begin{verbatim}
python3 -O verifiers/verify_gauss_manin_lcm_witt_carries_monodromy.py
python3 -O verifiers/verify_multikernel.py --filter gauss_manin_lcm_witt_carries_monodromy
\end{verbatim}
}
Across all five independent checkers (\texttt{lean 4.37.1}, \texttt{leanchecker-paranoid}, \texttt{con-leche --verified}, \texttt{con-ron}, and \texttt{nanoda\ub bin} after planted \texttt{sorryAx}, custom-axiom, and corrupted-proof self-tests), all $6/6$ modules ($21$ exported theorems, $1{,}183$ active lines, $4.97\,\mathrm{MiB}$ total \texttt{ndjson} export) pass with literal empty axiom footprint \texttt{[]}.

\bibliographystyle{plain}
\bibliography{references}

\end{document}